\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,txfonts,microtype}
\usepackage{xcolor,graphicx}
\usepackage{caption,flafter}
\usepackage{float}
\floatstyle{ruled}
\newfloat{algorithm}{tbp}{loa}
\floatname{algorithm}{Algorithm}
\usepackage[numbers,sort&compress]{natbib}

\usepackage[colorlinks=true,allcolors=blue!54!black,bookmarksdepth=2]{hyperref}
\newcommand{\doi}[1]{doi: \begingroup\urlstyle{rm}\href{https://doi.org/#1}{\nolinkurl{#1}}\endgroup}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {2.2ex \@plus .6ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{colonequal}{2254}
  \ifdefined\pdfliteral
    \ifnum\pdfoutput>0\relax
      \let\originalmapsto\mapsto
      \let\originallongmapsto\longmapsto
      \newcommand{\copymappingarrow}[2]{\mathrel{%
        \pdfliteral direct {/Span << /ActualText <FEFF#1> >> BDC}%
        #2\pdfliteral direct {EMC}}}
      \renewcommand{\mapsto}{\copymappingarrow{21A6}{\originalmapsto}}
      \renewcommand{\longmapsto}{\copymappingarrow{27FC}{\originallongmapsto}}
    \fi
  \fi
\fi

\newcommand{\defeq}{\coloneqq}
\newcommand{\T}{\mathsf T}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\Fin}{K_{\mathrm{in}}}
\newcommand{\Fout}{K_{\mathrm{out}}}
\newcommand{\Ex}{E_{\mathrm{sc}}}
\newcommand{\Mt}{M_n(q)}
\newcommand{\Alice}{AC\,C'}
\newcommand{\Bob}{B\,A'B'}

\newcommand{\sx}{\sigma_{AC}}
\newcommand{\sy}{\sigma_B}
\newcommand{\sz}{\sigma_{A'B'}}
\newcommand{\se}{\sigma_{C'}}
\newcommand{\logb}{\log_2}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\qgset}{\mathcal S}
\newcommand{\gram}{\mathcal V}
\newcommand{\mnorm}[1]{\norm{#1}_\infty}
\newcommand{\Rec}{F_{\mathrm{rec}}}
\newcommand{\CMI}[1]{I_{#1}(R;A|B)_\psi}
\newcommand{\pa}{\delta_{\rm Alice}}
\newcommand{\pb}{\delta_{\rm Bob}}

\newcommand{\wt}[1]{\sigma_{#1,n}}

\hypersetup{pdfauthor={Vishal Singh, Mark M. Wilde}}

\hypersetup{pdftitle={The strong converse exponent of quantum state redistribution}}
\begin{document}
\vspace*{0pt}
\begin{center}
{\LARGE\bfseries The strong converse exponent of\\quantum state redistribution\par}
\vspace{1em}
{\large Vishal Singh$^1$ and Mark M. Wilde$^2$\par}
\vspace{0.55em}
{\small\itshape $^1$Mathematical Quantum Information RIKEN Hakubi Research Team,\\
RIKEN Pioneering Research Institute and RIKEN Center for Quantum Computing,\\
Wako, Saitama 351-0198, Japan\\
$^2$School of Electrical and Computer Engineering,\\
Cornell University, Ithaca, New York 14850, USA\par}
\end{center}
\vspace{0.6em}
\begin{abstract}
How fast does the fidelity of quantum state redistribution decay when Alice sends too few qubits? For one-way quantum communication with unlimited preshared entanglement, we determine the strong converse exponent in terms of a new additive R\'enyi conditional mutual information. As the order increases from one half to one, this quantity interpolates monotonically between the negative logarithm of the fidelity of recovery and the conditional mutual information. The fidelity of recovery is defined as the largest fidelity Bob can attain by reconstructing the missing share from his own. A single matrix connects recovery and state redistribution. We trace out the reference and arrange the resulting matrix entries so that Alice's input and output specify a column and Bob's input and output specify a row. A weighted operator norm bounds the fidelity, and pairs of leading singular vectors yield a protocol attaining the exponent. The R\'enyi quantity vanishes exactly for quantum Markov chains. Both the information and the exponent are nonnegative and obey duality for pure states and data processing on the reference. When Bob has no side information, the R\'enyi quantity also obeys data processing on the transferred share and can exceed the singly minimized sandwiched R\'enyi mutual information. With side information, erasing part of that share can increase both the R\'enyi quantity and the exponent, even for a classical marginal. For explicit rational input, we approximate both quantities in polynomial time by semidefinite programming.
\end{abstract}

\clearpage
\begingroup
\small
\hypersetup{linktoc=all}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage

\begingroup
\linespread{0.96}\selectfont
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\section{Introduction}
\subsection{Background and motivation}
Suppose Alice holds the shares $A$ and $C$ and Bob holds the share $B$ of a pure state $\psi_{RABC}$. Alice would like to send $A$ to Bob while retaining $C$ and preserving all correlations with the inaccessible reference $R$. If Alice and Bob share entanglement in advance, how many qubits does Alice need to send?

For many independent copies, Devetak and Yard~\cite{DY,YD} determined the minimum asymptotic rate in qubits per copy for vanishing error to be
\begin{equation}
 \tfrac12 I(R;A|B)_\psi
 =\tfrac12\left[H(RB)_\psi+H(AB)_\psi-H(B)_\psi-H(RAB)_\psi\right].
 \label{eq:threshold}
\end{equation}
Here the von Neumann entropy in bits is defined as $H(S)_\psi\defeq-\Tr[\psi_S\logb\psi_S]$. If Alice communicates at a lower rate, how rapidly does the fidelity with the desired state decrease? Berta, Christandl, and Touchette~\cite{BCT} proved an exponential strong converse, and Leditzky, Wilde, and Datta~\cite{LWD} gave explicit R\'enyi bounds on the rate of decay. The exact exponent remained open for quantum state redistribution. Related results give the exponents for quantum data compression~\cite{BY} and the entanglement cost of state merging~\cite{BCRT}.

Conditional mutual information also bounds the error of recovery. If $A$ is lost, how well can Bob reconstruct it from $B$ alone? Let $A'$ and $B'$ denote copies of $A$ and $B$, respectively, and let $\psi_{RA'B'}$ denote $\psi_{RAB}$ with the systems relabeled. For states $\rho,\tau$, the fidelity is defined as $F(\rho,\tau)\defeq\norm{\sqrt\rho\sqrt\tau}_1^2$, where the trace norm is defined as $\norm X_1\defeq\Tr[\sqrt{X^\dagger X}]$. The \emph{fidelity of recovery} of Seshadreesan and Wilde~\cite[Definition~1]{SW} is defined as
\begin{equation}
 \Rec(A;R|B)_\psi\defeq
 \max_{\mathcal R\colon B\to A'B'}
 F\!\left(\psi_{RA'B'},(\operatorname{id}_R\otimes\mathcal R)(\psi_{RB})\right),
 \label{eq:rec}
\end{equation}
where the maximum is over all channels from $B$ to $A'B'$. The first argument $A$ specifies the share to be recovered. With our convention for fidelity, the inequality of Fawzi and Renner~\cite[Theorem~5.1]{FR} implies that $I(R;A|B)_\psi\geq-\logb\Rec(A;R|B)_\psi$. Thus, when the communication rate in \eqref{eq:threshold} is small, Bob can already recover $A$ with high fidelity from a single copy of $\psi_{RB}$.

\subsection{Summary of results}
Our two main contributions are an exact characterization of the strong converse exponent of quantum state redistribution and the introduction of a R\'enyi conditional mutual information with an operational interpretation.

The first contribution resolves the question of how rapidly the optimal fidelity decreases when the communication rate is below the threshold in \eqref{eq:threshold}. Leditzky, Wilde, and Datta~\cite{LWD} established two lower bounds on this exponent in terms of R\'enyi information quantities. We determine the exponent exactly and give an example in \eqref{eq:strictLWD} for which both bounds are strictly below it.

Our second contribution arises from the characterization of the exponent itself. We introduce a R\'enyi conditional mutual information $\CMI{\alpha}$ that is additive, nonnegative, and nondecreasing in the order $\alpha$. Optimizing over the order gives the exact rate of decay of the fidelity. To state this result, let $F_n^\star(q)$ be the optimal fidelity for $n$ copies when Alice can send one quantum message of dimension at most $\lfloor 2^{nq}\rfloor$, with no free classical communication or feedback. For every $q\geq0$, Theorem~\ref{thm:main} gives
\begin{equation}
 \Ex(q)=\lim_{n\to\infty}-\frac1n\logb F_n^\star(q)
 =\sup_{1/2<\alpha<1}\frac{1-\alpha}{\alpha}
 \left[\CMI{\alpha}-2q\right].
 \label{eq:introexp}
\end{equation}
Several R\'enyi generalizations of conditional mutual information have been proposed~\cite{BSW,RAW}. Our definition in \eqref{eq:renyi} results from optimizing a bound on the fidelity of state redistribution. To see how, let $C'$ be Alice's output and write $\psi_{rabc}\defeq\langle r,a,b,c|\psi\rangle$. The entries of the matrix central to our proof are defined as
\begin{equation}
 G_{b a'b',\,a c c'}\defeq\sum_r\psi_{rabc}\overline{\psi_{ra'b'c'}}
 =\bra{a,b,c}\psi_{ABC}\ket{a',b',c'}.
 \label{eq:Gintro}
\end{equation}
Alice's input $AC$ and output $C'$ specify a column. Bob's input $B$ and output $A'B'$ specify a row. After weighting these four spaces, we use the largest singular value to bound the fidelity of every protocol. To attain the exponent we construct an encoder and a decoder from the corresponding singular vectors. The key is to average the left and right singular vectors as pure states with the same probabilities. The marginal states of the two mixtures give all four optimal weights.

Theorem~\ref{thm:limits} connects two information quantities with seemingly different operational interpretations. In particular,
\begin{equation}
 \lim_{\alpha\downarrow1/2}\CMI{\alpha}=-\logb\Rec(A;R|B)_\psi,\qquad
 \lim_{\alpha\uparrow1}\CMI{\alpha}=I(R;A|B)_\psi .
 \label{eq:introlimits}
\end{equation}
Thus \eqref{eq:introexp} involves an interpolation between the two sides of the Fawzi--Renner inequality. Since $\CMI{\alpha}$ increases to $I(R;A|B)_\psi$ and the prefactor in \eqref{eq:introexp} tends to zero as $\alpha$ approaches one, the exponent is positive precisely when $2q<I(R;A|B)_\psi$. Additivity at the lower endpoint recovers the multiplicativity of the fidelity of recovery~\cite{BT}.

The R\'enyi conditional mutual information vanishes exactly for quantum Markov chains. Both $\CMI{\alpha}$ and $\Ex(q)$ are nonnegative, invariant under exchanging $B$ and $C$ in the pure state $\psi_{RABC}$, and nonincreasing under channels on $R$ (Section~\ref{sec:structural}). When $B$ is trivial, both quantities obey data processing on $A$, and $\CMI{\alpha}$ can strictly exceed the singly minimized sandwiched R\'enyi mutual information (Proposition~\ref{prop:j}). When $B$ is nontrivial, erasing part of $A$ can increase both $\CMI{\alpha}$ and $\Ex(q)$, even for classical $\psi_{RAB}$. In the same example, $\Ex(0)$ can strictly exceed $-\logb\Rec(A;R|B)_\psi$ (Appendix~\ref{app:erasure}).

For three regions $A,B,C$ of a pure many-body state with complement $R$, one semidefinite program on $\psi_{ABC}$ gives $\CMI{\alpha}$ for rational $\alpha\in[1/2,1)$. A search over orders gives the exponent. For pure qubit stabilizer states, $\CMI{\alpha}=I(R;A|B)_\psi$ at all orders and $\Ex(q)=\max\{I(R;A|B)_\psi-2q,0\}$. Consequently, we can compute both quantities directly from the stabilizer generators by Gaussian elimination over the binary field (Corollary~\ref{cor:flat}).

We also determine the strong converse exponents for state splitting, state merging, decoupling with a fixed reference marginal, and blind quantum data compression. Preshared entanglement leaves the exponents for state merging and blind quantum data compression unchanged (Corollaries~\ref{cor:merge} and~\ref{cor:compression}). A catalyst leaves the decoupling exponent unchanged (Corollary~\ref{cor:dec}), resolving a question of Li and Yao~\cite[Section~VII]{LYsc} for a fixed reference marginal. Finally, for state redistribution by one-way classical communication with unlimited preshared entanglement, the exponent at a rate of $r$ bits per copy is $\Ex(r/2)$ (Corollary~\ref{cor:classical}).

\subsection{Organization of the paper}
Sections~\ref{sec:task} and~\ref{sec:theorem} derive $G$ and prove the converse. Sections~\ref{sec:opt} and~\ref{sec:code} construct a protocol from pairs of singular vectors using matching random signs. Section~\ref{sec:limits} establishes \eqref{eq:introlimits}. Section~\ref{sec:corollaries} connects the exponent to splitting, merging, decoupling, compression, and classical communication. Section~\ref{sec:properties} studies properties and computation. Appendices~\ref{app:examples} and~\ref{sec:computation} give examples and the complexity analysis.

\par\endgroup
\begin{figure}[!t]
\centering
\includegraphics[width=160mm]{figures/protocol.pdf}
\caption{Quantum state redistribution. Time runs from left to right. Alice sends the $M$-dimensional system $Q$ to Bob, keeping $C'$. The shared state $\chi_{T_AT_B}$ is independent of the source. The reference $R$ is inaccessible. The projection on the right tests the joint state against the pure target in \eqref{eq:fid}. It is used only to evaluate the protocol.}\label{fig:protocol}
\end{figure}

\newpage
\section{From the protocol to the matrix \texorpdfstring{$G$}{G}}\label{sec:task}
To see how the matrix $G$ in \eqref{eq:Gintro} enters the exponent in \eqref{eq:introexp}, let us return to the task of quantum state redistribution. Suppose first that Alice and Bob act locally without communicating or sharing entanglement. The overlap with the desired state is bilinear in the entries of their local maps. The coefficients are precisely the entries of $G$. We then show how the same matrix determines the optimal fidelity when Alice and Bob share entanglement and Alice sends a quantum message.

\subsection{Quantum state redistribution and its strong converse exponent}
Figure~\ref{fig:protocol} depicts a state redistribution protocol. We take all systems to be finite dimensional, with $|S|$ denoting the dimension of system $S$. The source state vector is $\ket\psi_{RABC}$ and its density operator is $\psi_{RABC}$.

\begin{figure}[!t]
\centering
\includegraphics[width=160mm]{figures/realignment.pdf}
\caption{Reading one entry of $G$ in \eqref{eq:G}. (a) Summing over $r$ gives an entry of $\rho_{ABC}$. (b) Keep all six outer indices and group them by laboratory. A column specifies an encoder entry and a row specifies a decoder entry. The arrow changes the way we read the array. It represents no physical operation.}\label{fig:G}
\end{figure}

Alice and Bob share a state $\chi_{T_AT_B}$ independent of $\psi_{RABC}$. We take it to be pure by giving Alice a purification. Alice and Bob apply the encoder and decoder
\begin{equation}
 \mathcal E\colon ACT_A\to C'Q,\qquad
 \mathcal D\colon QBT_B\to A'B',\qquad |Q|=M .
 \label{eq:channels}
\end{equation}
The ideal output $\ket\psi_{RA'B'C'}$ is the input with $ABC$ relabeled as $A'B'C'$. Since the target is pure, we can evaluate the fidelity by projecting onto it. Suppressing identity channels, the actual output and the fidelity are defined as
\begin{equation}
 \omega_{RA'B'C'}\defeq(\mathcal D\circ\mathcal E)(\psi_{RABC}\otimes\chi_{T_AT_B}),
 \qquad F\defeq\bra\psi\omega_{RA'B'C'}\ket\psi .
 \label{eq:fid}
\end{equation}

For $n$ independent copies, write $A^n\defeq A_1\cdots A_n$ and similarly for the other systems. Let $\omega_{R^n(A')^n(B')^n(C')^n}$ be the output in \eqref{eq:fid} for the source state $\psi_{RABC}^{\otimes n}$ and collective channels acting on the corresponding $n$ shares. For positive integers $n,M$, the optimal fidelity is defined as
\begin{equation}
 F_n(M)\defeq\sup_{\chi,\mathcal E,\mathcal D:\,|Q|\leq M}
 F\!\left(\psi_{RA'B'C'}^{\otimes n},\omega_{R^n(A')^n(B')^n(C')^n}\right).
 \label{eq:Fn}
\end{equation}
We allow arbitrary finite-dimensional preshared entanglement and impose no final entanglement requirement. A smaller message embeds isometrically into a message of dimension $M$, so we can always take $|Q|=M$. For a rate $q\geq0$ in qubits per copy, the message dimension and the corresponding optimal fidelity are defined as
\begin{equation}
 \Mt\defeq\lfloor2^{nq}\rfloor,\qquad F_n^\star(q)\defeq F_n(\Mt).
 \label{eq:rate}
\end{equation}
The \emph{strong converse exponent} of quantum state redistribution at rate $q$ is defined as
\begin{equation}
 \Ex(q)\defeq\liminf_{n\to\infty}-\frac1n\logb F_n^\star(q).
 \label{eq:exdef}
\end{equation}
For every $0<\beta<\Ex(q)$, all protocols at rate $q$ have fidelity at most $2^{-n\beta}$ for all sufficiently large $n$. Conversely, if $\beta>\Ex(q)$, then for infinitely many $n$ there exists a protocol at this rate with fidelity greater than $2^{-n\beta}$. Theorem~\ref{thm:main} shows that the limit inferior in \eqref{eq:exdef} is a limit and evaluates it.

\subsection{Why are the indices grouped by party?}\label{sec:matrix}
The matrix $G$ in \eqref{eq:Gintro} separates the dependence on the source from the choice of channels. To see why, first omit the message and shared state.

Let $\rho_{ABC}\defeq\Tr_R[\psi_{RABC}]$. Take one Kraus operator $U\colon AC\to C'$ for Alice and one $V\colon B\to A'B'$ for Bob. Neither acts on $R$, so the same $r$ occurs in both amplitudes. In fixed product bases, with tensor factors ordered by their labels,
\begin{equation}
 \bra\psi(I_R\otimes U\otimes V)\ket\psi
 =\sum_{a,b,c,a',b',c'}\underbrace{\left(\sum_r\psi_{rabc}\overline{\psi_{ra'b'c'}}\right)}_{\displaystyle \rho_{abc,a'b'c'}} U_{c',ac}V_{a'b',b}.
 \label{eq:local}
\end{equation}
Fixing $U_{c',ac}$ leaves a sum over precisely the indices of $V_{a'b',b}$. We therefore arrange the entries of $\rho_{ABC}$ in the rectangular matrix
\begin{equation}
 G\colon A\otimes C\otimes C'\to B\otimes A'\otimes B',
 \qquad G_{b a'b',\,a c c'}=\rho_{abc,a'b'c'} .
 \label{eq:G}
\end{equation}
Figure~\ref{fig:G} shows how a single entry keeps its value and phase. The row of $\rho$ lists the source coordinates, whereas the row of $G$ lists Bob's. Only the transferred share has its indices $a,a'$ on opposite sides of $G$. Both $c,c'$ are in its column and both $b,b'$ in its row. Related rearrangements arise in rank-one quantum games~\cite{CJPP}.

Using the input-first convention of~\cite[Eq.~(2.2.36)]{KLW}, the entries of the vectors $u\defeq\operatorname{vec}(U)$ and $v\defeq\operatorname{vec}(V)$ are defined as
\begin{equation}
 u_{acc'}\defeq U_{c',ac},\qquad v_{ba'b'}\defeq V_{a'b',b}.
 \label{eq:vec}
\end{equation}
Thus the amplitude in \eqref{eq:local} can be written as
\begin{equation}
 \bra\psi_{RA'B'C'}(I_R\otimes U\otimes V)\ket\psi_{RABC}
 =v^\T G u=\bra{\overline v}G\ket u .
 \label{eq:bilinear}
\end{equation}
To see why the transpose matters, let $C$ be trivial and take
\begin{equation}
 \ket\psi_{RAB}=\frac{\ket{000}}{\sqrt2}+\frac{\ket{101}}{2}
                      +\frac{\ii\ket{110}}{2},\qquad
 \rho_{01,10}=-\frac{\ii}{4}=G_{110,0}.
 \label{eq:complex}
\end{equation}
This entry multiplies $U_0 V_{10,1}$. The target is already conjugated in \eqref{eq:local}. We will therefore conjugate a left singular vector to obtain Bob's map.

\subsection{Optimizing the overlap over local contractions}\label{sec:amp}
We now include the message and preshared entanglement in Figure~\ref{fig:protocol}. The output in \eqref{eq:fid} can be mixed even when the source and shared state are pure. By keeping the local environments we can still express the fidelity in terms of a single amplitude.

Let $L_A$ and $L_B$ denote the local environments of Alice and Bob. We will test their joint state against a unit vector $\ket\zeta_{L_AL_B}$. In Schmidt bases for the shared state and the testing vector, we have
\begin{equation}
 \ket\chi_{T_AT_B}=\sum_{k=1}^{\Fin}\sqrt{\lambda_k}\ket{k,k},\qquad
 \ket\zeta_{L_AL_B}=\sum_{\ell=1}^{\Fout}\sqrt{\mu_\ell}\ket{\ell,\ell}.
 \label{eq:schmidt}
\end{equation}
Here $\lambda$ and $\mu$ are probability distributions. We can pad each Schmidt decomposition with zeros and enlarge the smaller space of each pair so that $|T_A|=|T_B|=\Fin$ and $|L_A|=|L_B|=\Fout$.

Consider two linear maps of operator norm at most one, called contractions,
\begin{equation}
 U\colon ACT_A\to C'L_AQ,\qquad V\colon BT_BQ\to A'B'L_B .
 \label{eq:contractions}
\end{equation}
At each $k,\ell$ and each message index $m\in\{1,\ldots,M\}$, the entry vectors of the corresponding blocks of $U$ and $V$ are defined as
\begin{subequations}
\begin{equation}
 (u_{k\ell m})_{acc'}\defeq U_{c'\ell m,ack},\qquad
 (v_{k\ell m})_{ba'b'}\defeq V_{a'b'\ell,bkm}.
 \label{eq:blocks}
\end{equation}
When writing the blocks themselves, we put output indices before the comma and input indices after it. Thus
\begin{equation}
 \operatorname{vec}(U_{\ell m,k})=u_{k\ell m},\qquad
 \operatorname{vec}(V_{\ell,km})=v_{k\ell m}.
 \label{eq:blockmaps}
\end{equation}
\end{subequations}
In particular, $m$ labels an output of Alice and an input of Bob. The overlap with the target and the testing vector is defined as
\begin{align}
 \mathcal A_G(U,V)
 &\defeq(\bra\psi_{RA'B'C'}\otimes\bra\zeta_{L_AL_B})
 VU(\ket\psi_{RABC}\otimes\ket\chi_{T_AT_B})\label{eq:ampdef}\\
 &=\sum_{k,\ell,m}\sqrt{\lambda_k\mu_\ell}\,
 v_{k\ell m}^{\T}G u_{k\ell m} .
 \label{eq:amp}
\end{align}
We suppress the identity maps and the dependence on $\lambda,\mu$ in the notation. To see the second equality, insert $\sum_m\proj m_Q=I_Q$ between $U$ and $V$ and expand the two vectors in \eqref{eq:schmidt}. For fixed $k,\ell,m$, the remaining contraction is precisely \eqref{eq:local} with the blocks in \eqref{eq:blocks}.

\begin{lemma}[Optimal fidelity as an overlap]\label{lem:amp}
Fix a pure source state $\psi_{RABC}$ and positive integers $n,M$. Let $G$ be the matrix in \eqref{eq:G} and let $F_n(M)$ be the optimal fidelity in \eqref{eq:Fn} for one quantum message and unrestricted preshared entanglement. In terms of the amplitude in \eqref{eq:amp},
\begin{equation}
 F_n(M)=\sup_{\Fin,\Fout,\lambda,\mu,U,V}
              |\mathcal A_{G^{\otimes n}}(U,V)|^2 .
 \label{eq:optamp}
\end{equation}
The supremum ranges over positive integers $\Fin,\Fout$, probability distributions $\lambda,\mu$ as in \eqref{eq:schmidt}, and contractions $U,V$ as in \eqref{eq:contractions} with $|Q|=M$. In \eqref{eq:contractions}--\eqref{eq:amp} replace each source and target system by its $n$ copies, keeping one message and one shared state. The matrix $G^{\otimes n}$ acts factorwise with like systems grouped together.
\end{lemma}

\begin{proof}
We first prove the inequality $\leq$ in \eqref{eq:optamp} by obtaining two contractions from a protocol. We then prove the inequality $\geq$ by constructing a protocol from two contractions.

The matrix for the $n$-copy source is $G^{\otimes n}$ because the sum over $r^n$ in \eqref{eq:Gintro} factors into $n$ sums over the individual reference indices. Throughout this proof $U$ and $V$ can act collectively on the $n$ copies.

\paragraph{From channels to contractions.}
Fix a protocol in \eqref{eq:Fn}. If the shared state is mixed, give Alice the purifying system and let her encoder ignore it. Choose isometric extensions $U,V$ of the two channels, with environments $L_A,L_B$ as in \eqref{eq:contractions}. Their joint output state vector $\ket\Omega$ purifies the protocol output $\omega_{R^n(A')^n(B')^n(C')^n}$. Taking the partial inner product with the target gives an unnormalized vector on the two environments, defined as
\begin{equation}
 \ket\xi_{L_AL_B}\defeq
 (\bra\psi_{RA'B'C'}^{\otimes n}\otimes I_{L_AL_B})\ket\Omega .
 \label{eq:xi}
\end{equation}
Since $\omega_{R^n(A')^n(B')^n(C')^n}=\Tr_{L_AL_B}[\proj\Omega]$, the fidelity of this particular protocol satisfies
\begin{align}
 \bra\psi^{\otimes n}\omega_{R^n(A')^n(B')^n(C')^n}\ket\psi^{\otimes n}
 &=\Tr\!\left[(\psi_{RA'B'C'}^{\otimes n}\otimes I_{L_AL_B})\proj\Omega\right]\label{eq:xinorm}\\
 &=\norm{\ket\xi}^2
 =\max_{\norm{\ket\zeta}=1}|\langle\zeta|\xi\rangle|^2 .
 \label{eq:maxzeta}
\end{align}
Cauchy--Schwarz gives the last equality, with the maximum attained by $\ket\zeta=\ket\xi/\norm{\ket\xi}$ whenever $\ket\xi\ne0$. If $\ket\xi=0$, every unit vector works.

Choose Schmidt bases for $\ket\chi$ and a maximizing $\ket\zeta$ as in \eqref{eq:schmidt}. If we enlarge an input space, extend the corresponding map by zero on the unused coordinates. This preserves the overlap and gives a contraction. Comparing \eqref{eq:xi} with \eqref{eq:ampdef} gives $\langle\zeta|\xi\rangle=\mathcal A_{G^{\otimes n}}(U,V)$. Taking the supremum over protocols as in \eqref{eq:Fn} proves
\begin{equation}
 F_n(M)\leq\sup_{\Fin,\Fout,\lambda,\mu,U,V}
              |\mathcal A_{G^{\otimes n}}(U,V)|^2 .
 \label{eq:optle}
\end{equation}

\paragraph{From contractions to channels.}
Fix a choice of $\Fin,\Fout,\lambda,\mu,U,V$ on the right side of \eqref{eq:optamp}. We can use the contraction $U$ as one Kraus operator of a channel. Indeed, let $\tau_{(C')^n L_AQ}$ be an arbitrary state. Alice's channel before discarding $L_A$ is defined as
\begin{equation}
 \widehat{\mathcal E}(X)\defeq
 UXU^\dagger+\Tr[(I-U^\dagger U)X]\,\tau_{(C')^n L_AQ}.
 \label{eq:complete}
\end{equation}
The second map is completely positive because $I-U^\dagger U\geq0$, and the two traces add to $\Tr[X]$. Construct Bob's channel $\widehat{\mathcal D}$ from $V$ in the same way. Alice and Bob use these channels with the shared state in \eqref{eq:schmidt} and discard $L_A,L_B$.

Denote the joint output state before discarding the environments by $\widehat\omega$. Expanding both channels as in \eqref{eq:complete} gives four positive semidefinite terms. The term obtained by using $U$ and $V$ is $\proj\phi$, where $\ket\phi\defeq VU(\ket\psi^{\otimes n}\otimes\ket\chi)$. The optimal fidelity is at least that of the protocol just constructed. Since $\widehat\omega\geq\proj\phi$ and $I_{L_AL_B}\geq\proj\zeta_{L_AL_B}$, we obtain
\begin{align}
 F_n(M)&\geq\Tr[(\psi_{RA'B'C'}^{\otimes n}\otimes I_{L_AL_B})\widehat\omega]\label{eq:completeF}\\
 &\geq \Tr[(\psi_{RA'B'C'}^{\otimes n}\otimes I_{L_AL_B})\proj\phi]\label{eq:completephi}\\
 &\geq \Tr[(\psi_{RA'B'C'}^{\otimes n}\otimes\proj\zeta_{L_AL_B})\proj\phi]
 =|\mathcal A_{G^{\otimes n}}(U,V)|^2 .
 \label{eq:completeamp}
\end{align}
The vector $\ket\zeta$ is used only to bound the fidelity. Alice and Bob need neither a joint measurement of their environments nor any prescribed final entanglement. Taking the supremum over all our choices gives
\begin{equation}
 F_n(M)\geq\sup_{\Fin,\Fout,\lambda,\mu,U,V}
              |\mathcal A_{G^{\otimes n}}(U,V)|^2 .
 \label{eq:optge}
\end{equation}
Combining \eqref{eq:optle} and \eqref{eq:optge} proves \eqref{eq:optamp}.
\end{proof}

\subsection{Choice of coordinates and supports}\label{sec:bases}
In the converse we will use eigenbases of four different states. We explain why we can choose these bases independently and on which spaces we can take inverse powers.

We can change bases separately on $AC,C',B,A'B'$. If $W_S$ has the new basis vectors of $S$ as columns in the old basis, \eqref{eq:Gintro} gives
\begin{equation}
 G\ \longmapsto\ LGJ,\quad
 L\defeq W_B^\dagger\otimes W_{A'B'}^\T,\qquad
 J\defeq\overline W_{AC}\otimes W_{C'} .
 \label{eq:coord}
\end{equation}
The entry vectors $u,v$ in \eqref{eq:vec} become $J^\dagger u,\overline L v$, preserving $v^\T G u$. 

Choose bases adapted to the supports of the four marginal states. In the matrices and local maps below, the labels $AC,C',B,A'B'$ refer to the spaces
\begin{equation}
 \supp\psi_{AC},\qquad \supp\psi_{C'},\qquad
 \supp\psi_B,\qquad \supp\psi_{A'B'},
 \label{eq:spaces}
\end{equation}
respectively. We choose these physical bases before deleting the unoccupied coordinates. Then a label such as $ac$ can name one joint basis vector. In the original bases, the coordinates of $u$ on $AC$ and of $\overline v$ on $A'B'$ would instead belong to the complex conjugates of the corresponding supports, by \eqref{eq:coord}. Compressing the maps to these supports preserves the overlap in \eqref{eq:amp}. Restricted maps extend by zero.

On these supports, fixing any one of the four coordinates to a unit vector leaves a nonzero array in $G$. For example, conditioning the source on a unit vector of $AC$ gives a nonzero vector on $RB$. Its components $\ket w_R$ at fixed $b$ lie in $\supp\psi_R$. Contracting one with the conjugated target gives squared norm $\bra w\psi_R\ket w$, positive for every nonzero component. The same argument applies at the other three coordinates because the source and target have the same marginal on $R$. By continuity and compactness of each unit sphere, the Euclidean norm of the remaining array is thus bounded away from zero, uniformly over the unit vector. We will use this fact to prove that the optimal weights are invertible.

\section{A R\'enyi formula for the exponent}\label{sec:theorem}
By Lemma~\ref{lem:amp}, it suffices to bound the amplitude in \eqref{eq:amp}. The largest singular value of $G$ bounds $|v^\T G u|$ up to the factor $\norm u\norm v$. Why can this factor be large? Even if the local map is the identity on a $d$-dimensional system, the vector of its entries has norm $\sqrt d$. Each of the $d$ columns contributes one to the squared norm.

We can avoid this dependence on $d$ by taking a weighted average of the squared column norms. We can also average the squared row norms. The following calculation explains why fractional powers of states arise when we combine the two estimates.

\subsection{Four weights and two parametrizations}
Let $U$ be a contraction, and write $u_{ji}$ for its entries in eigenbases of an input state and an output state with respective eigenvalues $x_i$ and $y_j$. Since $U^\dagger U\leq I$ and $UU^\dagger\leq I$, each column and each row has squared norm at most one. Thus
\begin{subequations}\label{eq:averages}
\begin{equation}
 \sum_i x_i\sum_j |u_{ji}|^2\leq 1,\qquad
 \sum_j y_j\sum_i |u_{ji}|^2\leq 1.
 \label{eq:rowcolumn}
\end{equation}
For $0<s<1$, H\"older's inequality gives
\begin{equation}
 \sum_{i,j}x_i^{1-s}y_j^s |u_{ji}|^2
 \leq\left(\sum_{i,j}x_i |u_{ji}|^2\right)^{1-s}
     \left(\sum_{i,j}y_j |u_{ji}|^2\right)^s\leq 1.
 \label{eq:weightedaverage}
\end{equation}
The left side is the squared norm of the vector with entries $x_i^{(1-s)/2}y_j^{s/2}u_{ji}$. This explains both the powers $1-s$ and $s$ and the factor of one half in each power. To preserve the overlap $v^\T G u$, we multiply the corresponding columns of $G$ by the inverse factors. We do the same for Bob's map, interchanging the roles of $s$ and $1-s$ and multiplying the rows of $G$ by the inverse factors.

We choose a state on each input and output space independently. Even after identifying each primed system with its unprimed copy, these four states need not be marginals of a common state on $ABC$. The tuple of states and the set of system labels are defined as
\begin{equation}
 \sigma\defeq(\sx,\se,\sy,\sz),\qquad \qgset\defeq\{AC,C',B,A'B'\},
 \label{eq:tuple}
\end{equation}
\end{subequations}
where each $\sigma_S$ is positive definite and has trace one on the corresponding support in \eqref{eq:spaces}. For $0\leq s\leq1$, the weighted matrix is defined as
\begin{equation}
 T_s(\sigma)\defeq
 (\sy^{-s/2}\otimes\sz^{-(1-s)/2})\,G\,
 (\sx^{-(1-s)/2}\otimes\se^{-s/2}).\label{eq:T}
\end{equation}
Here $G$ is the matrix defined in \eqref{eq:Gintro}, with rows and columns grouped as in \eqref{eq:G}. Thus the two factors on the left weight Bob's indices and those on the right weight Alice's indices. With these complementary choices, the powers in the two input averages add up to one, as do those in the two output averages. This allows us to split each Schmidt coefficient between the two local maps in Section~\ref{sec:converse}. The message index contributes a factor of $M$ to each of the two averages on $C'$ and $B$. Both have power $s$, so together they contribute $M^{s/2}M^{s/2}=M^s$ to the amplitude bound and $M^{2s}$ to the fidelity bound in \eqref{eq:physical}. A zero power denotes the identity. The operator norm $\mnorm{\cdot}$ is the largest singular value. Its minimum over the four weights is defined as
\begin{equation}
 L_s(\psi)\defeq\min_{\sigma}\mnorm{T_s(\sigma)}.
 \label{eq:L}
\end{equation}
The minimum is over all tuples $\sigma$ in \eqref{eq:tuple}. The function in the exponent is defined as
\begin{equation}
 c_\psi(s)\defeq-2\logb L_s(\psi).
 \label{eq:c}
\end{equation}
We can absorb a change of basis into the four weights. Indeed, under \eqref{eq:coord} the vectors $u$ and $\overline v$ become $J^\dagger u$ and $L\overline v$, respectively. Conjugating $\sx\otimes\se$ by $J^\dagger$ and $\sy\otimes\sz$ by $L$ therefore takes $T_s(\sigma)$ to $LT_s(\sigma)J$, preserving its singular values. In particular, to use eigenbases of the weights on $AC$ and $A'B'$ for the entry vectors, we use their complex conjugates as physical bases on these two systems. Since purifications of $\psi_{RAB}$ are related by an isometry on the support of $C$, $c_\psi(s)$ depends only on $\psi_{RAB}$.

Why is the minimum in \eqref{eq:L} attained? We can fix each state with zero exponent to be maximally mixed. In eigenbases of the weights, every inverse power in \eqref{eq:T} multiplies entries by factors at least one. If an eigenvalue of a state with a nonzero exponent tends to zero, the entries with that coordinate have a diverging common multiplier. By Section~\ref{sec:bases} their original Euclidean norm is bounded away from zero. Thus the sum of the squared magnitudes of all entries diverges. This sum equals the sum of the squares of the singular values, so the largest singular value diverges as well. We can therefore minimize over a compact set of positive definite states. The same argument applies uniformly for $s$ in any closed subinterval of $(0,1)$.

The parametrization $s=(1-\alpha)/\alpha$ puts the four powers in \eqref{eq:T} in R\'enyi form. For $1/2<\alpha<1$, the \emph{R\'enyi conditional mutual information} is defined as
\begin{equation}
 \CMI{\alpha}\defeq
 \frac{\alpha}{\alpha-1}\logb
 \min_{\sigma}\mnorm{
 (\sy^{\frac{\alpha-1}{2\alpha}}\otimes\sz^{\frac{1-2\alpha}{2\alpha}})G
 (\sx^{\frac{1-2\alpha}{2\alpha}}\otimes\se^{\frac{\alpha-1}{2\alpha}})}^2
 =\frac{c_\psi(s)}s .
 \label{eq:renyi}
\end{equation}
The minimum in \eqref{eq:renyi} is again over all tuples $\sigma$ in \eqref{eq:tuple}. Thus $s$ is convenient for optimizing the exponent and $\alpha$ for interpreting the endpoints. The first argument $R$ is the reference and the second $A$ is the share being transferred.

\begin{theorem}[Strong converse exponent]\label{thm:main}
Let $\psi_{RABC}$ be a pure state. Alice initially holds $AC$, Bob holds $B$, and Alice transfers $A$ to Bob using one quantum message and arbitrary preshared entanglement, with no free classical communication or feedback. For all positive integers $n,M$ and $0<s<1$, the optimal fidelity $F_n(M)$ in \eqref{eq:Fn} satisfies
\begin{equation}
 F_n(M)\leq M^{2s} L_s(\psi)^{2n},
 \label{eq:one}
\end{equation}
where $L_s(\psi)$ is the minimum in \eqref{eq:L} for the weighted matrix in \eqref{eq:T}. For every rate $q\geq0$, the strong converse exponent $\Ex(q)$ in \eqref{eq:exdef} is a limit. With $F_n^\star(q)$ as in \eqref{eq:rate}, $c_\psi(s)$ as in \eqref{eq:c}, and $\CMI{\alpha}$ as in \eqref{eq:renyi}, we have
\begin{align}
 \Ex(q)&=\lim_{n\to\infty}-\frac1n\logb F_n^\star(q)
 =\sup_{0<s<1}\{c_\psi(s)-2sq\}\label{eq:exponent}\\
 &=\sup_{1/2<\alpha<1}\frac{1-\alpha}{\alpha}
 \left[\CMI{\alpha}-2q\right].
 \label{eq:alphaexp}
\end{align}
Maximally entangled initial assistance suffices to attain this exponent.
\end{theorem}

We prove \eqref{eq:one} in the next subsection. It implies a lower bound on the exponent. For the reverse inequality, we will use the same four states that give the converse bound to construct a protocol in Sections~\ref{sec:opt} and~\ref{sec:code}.

\subsection{The converse and a bound on local maps}\label{sec:converse}
In the amplitude in \eqref{eq:amp}, each summand pairs a block of Alice's map with a block of Bob's map. We first bound a sum of this form for arbitrary pairs of maps. We then use that the blocks come from contractions to determine how much each of the four spaces contributes to the bound.

Let $(U_j)_j$ and $(V_j)_j$ be finite families of maps from $AC$ to $C'$ and from $B$ to $A'B'$, respectively. With their entry vectors $u_j,v_j$ defined as in \eqref{eq:vec}, the scalar $v_j^\T G u_j$ is the overlap associated with the pair. For nonnegative input weights $a_j$ and output weights $b_j$, the four operators associated with these maps are defined as
\begin{align}
 \Gamma_{AC}&\defeq\sum_j a_j(U_j^\dagger U_j)^\T,&
 \Gamma_{C'}&\defeq\sum_j b_j U_j U_j^\dagger,\label{eq:RA}\\
 \Gamma_B&\defeq\sum_j a_j V_j^\dagger V_j,&
 \Gamma_{A'B'}&\defeq\sum_j b_j(V_j V_j^\dagger)^\T .\label{eq:RB}
\end{align}
Why do the transposes occur on $AC$ and $A'B'$? We use the two vectors $\ket{u_j}$ and $\ket{\overline v_j}$ because $v_j^\T G u_j=\bra{\overline v_j}G\ket{u_j}$. For example, by \eqref{eq:vec},
\begin{equation}
 \bra{a,c}\Tr_{C'}[\proj{u_j}]\ket{\tilde a,\tilde c}
 =\sum_{c'}(U_j)_{c',ac}\overline{(U_j)_{c',\tilde a\tilde c}}
 =\bra{a,c}(U_j^\dagger U_j)^\T\ket{\tilde a,\tilde c}.
 \label{eq:partialU}
\end{equation}
Tracing out $AC$ instead gives $U_jU_j^\dagger$. For Bob the conjugation of the entry vector moves the transpose to the output. Thus each operator in \eqref{eq:RA}--\eqref{eq:RB} is a weighted sum of partial traces.

\begin{lemma}[Weighted bound on local maps]\label{lem:holder}
Let $G$ be the matrix in \eqref{eq:G} of a pure source $\psi_{RABC}$. Fix $s\in[0,1]$ and a tuple of positive definite states $\sigma=(\sigma_S)_{S\in\qgset}$ on the four spaces $\qgset=\{AC,C',B,A'B'\}$ in \eqref{eq:tuple}. All maps and states act on the supports in \eqref{eq:spaces}. Let $T_s(\sigma)$ be as in \eqref{eq:T}. For a finite index set, let $U_j\colon AC\to C'$ and $V_j\colon B\to A'B'$ be linear maps with entry vectors $u_j,v_j$ as in \eqref{eq:vec}. Given $a_j,b_j\geq0$, form the operators $\Gamma_S$ in \eqref{eq:RA}--\eqref{eq:RB}. The four exponents are defined as
\begin{equation}
 \theta_{AC}(s)=\theta_{A'B'}(s)\defeq1-s,\qquad
 \theta_B(s)=\theta_{C'}(s)\defeq s .
 \label{eq:theta}
\end{equation}
Then
\begin{equation}
 \left|\sum_j\sqrt{a_jb_j}\,v_j^\T G u_j\right|^2
 \leq\mnorm{T_s(\sigma)}^2\prod_{S\in\qgset}
 \big(\Tr[\sigma_S \Gamma_S]\big)^{\theta_S(s)} .
 \label{eq:holder}
\end{equation}
At either endpoint omit the factors with zero power.
\end{lemma}

\begin{proof}
There are two steps. We first distribute the scalar weights $\sqrt{a_jb_j}$ between Alice and Bob in such a way that we can use the operator norm of $T_s(\sigma)$. We then bound the resulting vector norms in terms of the four traces in \eqref{eq:holder}.

\paragraph{Distributing the weights.}
Take $0<s<1$. Undoing the inverse powers in \eqref{eq:T} gives
\begin{equation}
 G=(\sy^{s/2}\otimes\sz^{(1-s)/2})\,T_s(\sigma)\,
   (\sx^{(1-s)/2}\otimes\se^{s/2}).
 \label{eq:unweight}
\end{equation}
The exponents on the two inputs $AC$ and $B$ add to $1/2$, and the same is true on the two outputs $C'$ and $A'B'$. We can therefore assign $a_j$ to each input and $b_j$ to each output before taking the powers. The resulting vectors are defined as
\begin{align}
 \ket{x_j}&\defeq\big((a_j\sx)^{(1-s)/2}\otimes(b_j\se)^{s/2}\big)\ket{u_j},\label{eq:xj}\\
 \ket{y_j}&\defeq\big((a_j\sy)^{s/2}\otimes(b_j\sz)^{(1-s)/2}\big)\ket{\overline v_j}.\label{eq:yj}
\end{align}
The scalar factors in $\bra{y_j}T_s(\sigma)\ket{x_j}$ multiply to $\sqrt{a_jb_j}$. Using \eqref{eq:unweight}, the triangle inequality, the definition of the operator norm, and then Cauchy--Schwarz, we find
\begin{align}
 \left|\sum_j\sqrt{a_jb_j}\,v_j^\T G u_j\right|
 &=\left|\sum_j\bra{y_j}T_s(\sigma)\ket{x_j}\right|\label{eq:csstart}\\
 &\leq \mnorm{T_s(\sigma)}\sum_j\norm{x_j}\norm{y_j}\label{eq:csmiddle}\\
 &\leq \mnorm{T_s(\sigma)}
       \left(\sum_j\norm{x_j}^2\right)^{1/2}
       \left(\sum_j\norm{y_j}^2\right)^{1/2}.
 \label{eq:csend}
\end{align}
Here $\norm{\cdot}$ denotes the Euclidean norm.

\paragraph{Bounding the two sums.}
Consider Alice's sum in \eqref{eq:csend}. Write the components of $u_j$ in eigenbases of $\sx$ and $\se$, with eigenvalues $d_{ac}$ and $f_{c'}$, respectively. By \eqref{eq:xj} each squared magnitude $|(u_j)_{acc'}|^2$ appears with the weight $(a_jd_{ac})^{1-s}(b_jf_{c'})^s$. Thus
\begin{align}
 \sum_j\norm{x_j}^2
 &=\sum_{j,ac,c'}\big(a_jd_{ac}|(u_j)_{acc'}|^2\big)^{1-s}
                   \big(b_jf_{c'}|(u_j)_{acc'}|^2\big)^s\label{eq:split}\\
 &\leq\left(\sum_{j,ac,c'}a_jd_{ac}|(u_j)_{acc'}|^2\right)^{1-s}
       \left(\sum_{j,ac,c'}b_jf_{c'}|(u_j)_{acc'}|^2\right)^s\label{eq:scalarholder}\\
 &=(\Tr[\sx \Gamma_{AC}])^{1-s}(\Tr[\se \Gamma_{C'}])^s .
 \label{eq:hs}
\end{align}
In \eqref{eq:split} we used $|z|^2=(|z|^2)^{1-s}(|z|^2)^s$ for each entry $z$. Equation~\eqref{eq:scalarholder} is scalar H\"older's inequality with conjugate exponents $1/(1-s)$ and $1/s$ applied to the common index $(j,ac,c')$. To obtain \eqref{eq:hs}, sum first over the output index $c'$ in the first factor and the input index $ac$ in the second. The resulting sums are the diagonal entries of $\Gamma_{AC}$ and $\Gamma_{C'}$ in \eqref{eq:RA} after summing over $j$.

For Bob, the power on the input $B$ is $s$ after taking the norm squared in \eqref{eq:yj}. The power on the output $A'B'$ is $1-s$. Applying the same scalar inequality to the components of $\overline v_j$ in eigenbases of $\sy$ and $\sz$ and using \eqref{eq:RB} gives
\begin{equation}
 \sum_j\norm{y_j}^2\leq
 (\Tr[\sy\Gamma_B])^s(\Tr[\sz\Gamma_{A'B'}])^{1-s}.
 \label{eq:hsbob}
\end{equation}
Squaring \eqref{eq:csend} and substituting \eqref{eq:hs} and \eqref{eq:hsbob} proves \eqref{eq:holder}. At $s=0$, the two sums in \eqref{eq:csend} are exactly $\Tr[\sx\Gamma_{AC}]$ and $\Tr[\sz\Gamma_{A'B'}]$. At $s=1$ they are $\Tr[\se\Gamma_{C'}]$ and $\Tr[\sy\Gamma_B]$. In each case use the identity on the two spaces with zero power, even when a scalar weight is zero.
\end{proof}

\begin{proof}[Proof of the converse in Theorem~\ref{thm:main}]
Lemma~\ref{lem:amp} expresses $F_n(M)$ as a supremum of squared magnitudes of overlaps. Lemma~\ref{lem:holder} bounds each overlap in terms of four operators. We show that the message dimension $M$ enters exactly two of these bounds, once at the output of Alice's encoder and once at the input of Bob's decoder.

\paragraph{Where the message dimension enters.}
First consider one copy and fix contractions $U,V$ in \eqref{eq:contractions} and Schmidt probabilities $\lambda,\mu$ in \eqref{eq:schmidt}. In Lemma~\ref{lem:holder} take
\begin{equation}
 j=(k,\ell,m),\quad U_j=U_{\ell m,k},\quad V_j=V_{\ell,km},
 \quad a_j=\lambda_k,\quad b_j=\mu_\ell .
 \label{eq:blockchoice}
\end{equation}
By \eqref{eq:blockmaps}, the sum in \eqref{eq:holder} is precisely $\mathcal A_G(U,V)$ in \eqref{eq:amp}.

Consider Alice's input $AC$. For fixed $k$, the sum of $U_{\ell m,k}^\dagger U_{\ell m,k}$ over all output indices $\ell,m$ is the $k$th diagonal block of $U^\dagger U$. Since $U$ is a contraction, $U^\dagger U\leq I_{ACT_A}$. Taking the transpose preserves this inequality on each diagonal block. Therefore \eqref{eq:RA} gives
\begin{align}
 \Gamma_{AC}
 &=\sum_k\lambda_k
   \left(\sum_{\ell,m} U_{\ell m,k}^\dagger U_{\ell m,k}\right)^\T\label{eq:ain}\\
 &=\sum_k\lambda_k\left(\bra k_{T_A} U^\dagger U\ket k_{T_A}\right)^\T
 \leq \sum_k\lambda_k I_{AC}=I_{AC} .
 \label{eq:ainbound}
\end{align}
On Alice's output $C'$ the order of multiplication reverses. The diagonal blocks of $UU^\dagger\leq I_{C'L_AQ}$ now have two indices, $\ell$ and $m$. Only $\ell$ is averaged with a probability distribution. Thus
\begin{align}
 \Gamma_{C'}&=\sum_\ell\mu_\ell\sum_{m=1}^M
                 \sum_k U_{\ell m,k}U_{\ell m,k}^\dagger\label{eq:aout}\\
 &=\sum_\ell\mu_\ell\sum_{m=1}^M
    \bra{\ell,m}_{L_AQ}UU^\dagger\ket{\ell,m}_{L_AQ}
 \leq\sum_\ell\mu_\ell\sum_{m=1}^M I_{C'}=MI_{C'} .
 \label{eq:aoutbound}
\end{align}
The sum over $m$ was already inside a diagonal block in \eqref{eq:ain}. In \eqref{eq:aoutbound} it runs over $M$ different diagonal blocks.

Bob receives the message. Consequently his input blocks are indexed by $k,m$, and his output blocks are indexed by $\ell$ alone. Using $V^\dagger V\leq I_{BT_BQ}$ and $VV^\dagger\leq I_{A'B'L_B}$ in \eqref{eq:RB} gives
\begin{align}
 \Gamma_B
 &=\sum_k\lambda_k\sum_{m=1}^M
   \bra{k,m}_{T_BQ}V^\dagger V\ket{k,m}_{T_BQ}
 \leq MI_B,\label{eq:binbound}\\
 \Gamma_{A'B'}
 &=\sum_\ell\mu_\ell\left(\bra\ell_{L_B}VV^\dagger\ket\ell_{L_B}\right)^\T
 \leq I_{A'B'} .
 \label{eq:boutbound}
\end{align}

\paragraph{Combining the four estimates.}
Each state in the tuple $\sigma$ in \eqref{eq:tuple} has unit trace. The two operators bounded by $M$ times the identity in \eqref{eq:aoutbound} and \eqref{eq:binbound} both carry the power $s$ in \eqref{eq:theta}. Substituting the four bounds into \eqref{eq:holder} thus gives
\begin{align}
 |\mathcal A_G(U,V)|^2
 &\leq \mnorm{T_s(\sigma)}^2
 (\Tr[\sx\Gamma_{AC}])^{1-s}(\Tr[\se\Gamma_{C'}])^s
 (\Tr[\sy\Gamma_B])^s(\Tr[\sz\Gamma_{A'B'}])^{1-s}\label{eq:fourtraces}\\
 &\leq \mnorm{T_s(\sigma)}^2\,1^{1-s} M^s M^s 1^{1-s}
 =M^{2s}\mnorm{T_s(\sigma)}^2 .
 \label{eq:physical}
\end{align}
In particular, neither Schmidt rank appears in \eqref{eq:physical}.

\begin{figure}[!t]
\centering
\includegraphics[width=160mm]{figures/weights.pdf}
\caption{The four optimizing states for $0<s<1$ play two roles. Above, the arrows show how the matrix $T_s(\sigma)$ in \eqref{eq:T} acts on a right singular vector $\ket{u_i}$ as in \eqref{eq:pairs}. Below, taking the partial traces in \eqref{eq:mixtures}--\eqref{eq:marg} gives back the four weights. The same probabilities $p_i$ occur in both mixtures.}\label{fig:weights}
\end{figure}

\paragraph{Collective encoders and decoders.}
For $n$ copies we make the same argument with $G^{\otimes n}$ and the same single message of dimension $M$. The four states in Lemma~\ref{lem:holder} are ours to choose. Take a minimizing tuple $\sigma$ in \eqref{eq:L} for one copy and use $\sigma_S^{\otimes n}$ on each of the four corresponding spaces. Since powers act factorwise on tensor products, the weighted matrix in \eqref{eq:T} becomes $T_s(\sigma)^{\otimes n}$. We have imposed no product structure on the two contractions. Hence, by \eqref{eq:optamp}, \eqref{eq:physical}, and multiplicativity of the operator norm,
\begin{align}
 F_n(M)&=\sup_{\Fin,\Fout,\lambda,\mu,U,V}
       |\mathcal A_{G^{\otimes n}}(U,V)|^2\label{eq:nconverse}\\
 &\leq M^{2s}\mnorm{T_s(\sigma)^{\otimes n}}^2
 =M^{2s}L_s(\psi)^{2n}.
 \label{eq:nproduct}
\end{align}
This proves \eqref{eq:one}. With $M=\Mt\leq2^{nq}$ from \eqref{eq:rate}, taking the negative base-two logarithm in \eqref{eq:nproduct} and dividing by $n$ gives a lower bound of $c_\psi(s)-2sq$ for every $0<s<1$. Optimizing over $s$ yields
\begin{equation}
 -\frac1n\logb F_n^\star(q)\geq\sup_{0<s<1}\{c_\psi(s)-2sq\}.
 \label{eq:strong}
\end{equation}
This concludes the proof.
\end{proof}

\section{What do the optimizing states tell us?}\label{sec:opt}
A pair of singular vectors for the largest singular value in \eqref{eq:T} maximizes the weighted overlap. After undoing the weights, however, the two maps need not be contractions. We show that we can mix pairs so that their marginals reproduce the optimizing states (Figure~\ref{fig:weights}). Section~\ref{sec:code} uses these marginals to control both operator norms.

\begin{lemma}[Paired singular vectors]\label{lem:paired}
Let $\psi_{RABC}$ be a pure state, and let $0\leq s\leq1$. Suppose the four states $\sigma=(\sx,\se,\sy,\sz)$ in \eqref{eq:tuple} minimize the largest singular value of $T_s(\sigma)$ in \eqref{eq:T}, so that $\mnorm{T_s(\sigma)}=L_s(\psi)$ in \eqref{eq:L}. There exist a finite probability distribution $(p_i)_i$ and pairs of unit vectors $\ket{u_i}_{\Alice},\ket{v_i}_{\Bob}$ such that
\begin{align}
 T_s(\sigma)\ket{u_i}&=L_s(\psi)\ket{v_i},\qquad
 T_s(\sigma)^\dagger\ket{v_i}=L_s(\psi)\ket{u_i},\label{eq:pairs}\\
 \omega_{\Alice}&\defeq\sum_i p_i\proj{u_i},\qquad
 \nu_{\Bob}\defeq\sum_i p_i\proj{v_i},\label{eq:mixtures}\\
 \omega_{AC}&=\sx,\qquad\omega_{C'}=\se,\qquad
 \nu_B=\sy,\qquad \nu_{A'B'}=\sz .\label{eq:marg}
\end{align}
Here $\ket{v_i}$ is a left singular vector. We will conjugate it to obtain the entries of Bob's map in \eqref{eq:mapsB}. The marginal identities in \eqref{eq:marg} are required only for the spaces with $\theta_S(s)>0$ in \eqref{eq:theta}. These are all four spaces for $0<s<1$, the two spaces $AC,A'B'$ for $s=0$, and the two spaces $C',B$ for $s=1$.
\end{lemma}

\begin{proof}
If the largest singular value is degenerate, changing a weight can decrease the overlap for one maximizing pair and increase it for another. We first determine how the four marginals of a pair enter the derivative. We then choose a mixture whose marginals come as close as possible to the four optimizing states and show that the distance is zero.

\paragraph{Varying the weights.}
For fixed $s$ write $\theta_S\defeq\theta_S(s)$ as in \eqref{eq:theta} for $S\in\qgset$ in \eqref{eq:tuple}. First take $0<s<1$. The change of variables $X_S\defeq\sigma_S^{\theta_S}$ lets us vary positive definite operators freely. Indeed, for $p\geq1$ the Schatten $p$-norm is defined as $\norm X_p\defeq(\Tr[|X|^p])^{1/p}$. Dividing $X_S$ by $\norm{X_S}_{1/\theta_S}$ makes its $1/\theta_S$ power a state. Each inverse square root in \eqref{eq:T} then picks up a factor $\norm{X_S}_{1/\theta_S}^{1/2}$. To include these normalization factors, the objective function for a tuple $X=(X_S)_{S\in\qgset}$ of positive definite operators is defined as
\begin{equation}
 \Phi(s,X)\defeq\logb
 \mnorm{(X_B^{-1/2}\otimes X_{A'B'}^{-1/2})G
 (X_{AC}^{-1/2}\otimes X_{C'}^{-1/2})}
 +\tfrac12\sum_{S\in\qgset}\logb\norm{X_S}_{1/\theta_S}.
 \label{eq:phi}
\end{equation}
It follows that $\min_X\Phi(s,X)=\logb L_s(\psi)$, with $L_s(\psi)$ defined in \eqref{eq:L}. The same identity holds at either endpoint when we fix $X_S=I$ whenever $\theta_S=0$ and omit the corresponding summand in \eqref{eq:phi}.

Starting at $X_S=\sigma_S^{\theta_S}$ for the minimizing states, choose Hermitian operators $H_S$, with $H_S=0$ if $\theta_S=0$. For real $z$ sufficiently close to zero, the perturbed operators are defined as
\begin{equation}
 D_S(z)\defeq I+zH_S,\qquad X_S(z)\defeq X_S^{1/2}D_S(z)X_S^{1/2}.
 \label{eq:weightpath}
\end{equation}
To avoid differentiating inverse square roots, we express the norm in \eqref{eq:phi} at $X(z)$ as the maximum over unit vectors $\ket u,\ket v$ of
\begin{equation}
 \frac{|\bra v T_s(\sigma)\ket u|}
 {\sqrt{\bra u D_{AC}(z)\otimes D_{C'}(z)\ket u\,
         \bra v D_B(z)\otimes D_{A'B'}(z)\ket v}} .
 \label{eq:quotient}
\end{equation}
Indeed, for positive definite $Y,Z$, the norm of $Y^{-1/2}GZ^{-1/2}$ is the maximum of $|\bra y G\ket x|$ subject to $\bra x Z\ket x=\bra y Y\ket y=1$. Take $Z=X_{AC}(z)\otimes X_{C'}(z)$ and $Y=X_B(z)\otimes X_{A'B'}(z)$. Choose $\ket x$ proportional to $(X_{AC}^{-1/2}\otimes X_{C'}^{-1/2})\ket u$ and $\ket y$ proportional to $(X_B^{-1/2}\otimes X_{A'B'}^{-1/2})\ket v$. These choices cover all directions. The two normalization factors give the denominator in \eqref{eq:quotient}.

\paragraph{Where the marginals enter.}
At $z=0$ each maximizing pair in \eqref{eq:quotient} satisfies \eqref{eq:pairs} after choosing the phase of $\ket v$ to make the overlap positive. This choice leaves its marginals unchanged. The left singular vector $\ket v$ corresponds to the \emph{conjugate} of Bob's entry vector. For each pair of unit vectors $(u,v)$, denote the marginals of $\proj u$ on $AC,C'$ and of $\proj v$ on $B,A'B'$ by $m_S(u,v)$. For example,
\begin{equation}
 \left.\frac{\dd}{\dd z}\bra u D_{AC}(z)\otimes D_{C'}(z)\ket u\right|_{z=0}
 =\Tr[m_{AC}(u,v)H_{AC}]+\Tr[m_{C'}(u,v)H_{C'}].
 \label{eq:localvariation}
\end{equation}
Both expectations under the square root in \eqref{eq:quotient} equal one at zero. For the normalization terms in \eqref{eq:phi}, take $p=1/\theta_S$ when $\theta_S>0$. We use $\dd\Tr[X^p]=p\Tr[X^{p-1}\dd X]$ for $X>0$. This identity holds even when the perturbation does not commute with $X$. To see this, choose $a>\mnorm{X}$. In a neighborhood of $X$, we have $\mnorm{I-X/a}<1$. We can thus expand $X^p=a^p[I-(I-X/a)]^p$ in a binomial series and differentiate term by term. For each power of $I-X/a$, cyclicity of the trace makes all terms with one differentiated factor equal. Since $X_S^p=\sigma_S$, we obtain
\begin{equation}
 \left.\frac{\dd}{\dd z}\logb\norm{X_S(z)}_p\right|_{z=0}
 =\frac{\Tr[X_S^{p-1}X_S^{1/2}H_S X_S^{1/2}]}{(\ln2)\Tr[X_S^p]}
 =\frac{\Tr[\sigma_S H_S]}{\ln2}.
 \label{eq:normvariation}
\end{equation}
For a pair with $\bra v T_s(\sigma)\ket u\neq0$, the function $f_{u,v}(z)$ is defined as $\Phi(s,X(z))$ in \eqref{eq:phi} with the norm in the first logarithm replaced by the quotient in \eqref{eq:quotient} for this pair. Combining \eqref{eq:localvariation} and its counterpart for Bob with \eqref{eq:normvariation} gives
\begin{equation}
 f'_{u,v}(0)=\frac{1}{2\ln2}\sum_{S\in\qgset}\Tr[(\sigma_S-m_S(u,v))H_S].
 \label{eq:separate}
\end{equation}

\paragraph{What optimality implies.}
For every choice of the Hermitian operators $H_S$ in \eqref{eq:weightpath}, there is a pair maximizing \eqref{eq:quotient} at zero with $f'_{u,v}(0)\geq0$. To see this, for each sufficiently small $z>0$ choose a maximizing pair $(u_z,v_z)$ at $z$. Since $X(0)$ minimizes \eqref{eq:phi},
\begin{equation}
 f_{u_z,v_z}(z)=\Phi(s,X(z))\geq\Phi(s,X(0))\geq f_{u_z,v_z}(0).
 \label{eq:direction}
\end{equation}
With the pair fixed in \eqref{eq:direction}, the mean value theorem gives $f'_{u_z,v_z}(t_z)\geq0$ for some $0<t_z<z$. By compactness of the unit spheres we can take a sequence $z\downarrow0$ along which the pairs converge to a pair $(u,v)$. By continuity of \eqref{eq:quotient}, this pair maximizes the quotient at zero. Its overlap has magnitude $L_s(\psi)>0$, so the derivative is continuous in the pair and the parameter near $(u,v,0)$. Taking the limit gives $f'_{u,v}(0)\geq0$.

\paragraph{One distribution for both parties.}
Consider all tuples $\tau=(\tau_S)_{S:\theta_S>0}$ obtained by averaging the marginals $m_S(u,v)$ of maximizing pairs at zero with one finite probability distribution. These tuples form the convex hull of a compact set in finite dimensions. By Carath\'eodory's theorem, at most $1+\sum_{S:\theta_S>0}(|S|^2-1)$ pairs suffice, since each marginal has trace one. Thus the set of averages is itself compact. Choose a tuple $\tau$ minimizing the sum of squared distances $\sum_{S:\theta_S>0}\Tr[(\tau_S-\sigma_S)^2]$.

Take $H_S\defeq\tau_S-\sigma_S$ for $\theta_S>0$ and zero elsewhere. For this choice of direction, use \eqref{eq:direction} and the argument following it to obtain a maximizing pair $(u,v)$ at zero with $f'_{u,v}(0)\geq0$. For $0\leq t\leq1$, the tuple with entries $(1-t)\tau_S+t\,m_S(u,v)$ is another allowed average. The derivative from the right of its squared distance at $t=0$ is nonnegative by the choice of $\tau$. Dividing this derivative by two gives
\begin{equation}
 \sum_{S:\theta_S>0}\Tr[(m_S(u,v)-\tau_S)H_S]\geq0 .
 \label{eq:nearest}
\end{equation}
Adding \eqref{eq:nearest} to $2(\ln2)f'_{u,v}(0)\geq0$ from \eqref{eq:separate} cancels the marginals $m_S(u,v)$ and gives
\begin{equation}
 0\leq\sum_{S:\theta_S>0}\Tr[(\sigma_S-\tau_S)H_S]
 =-\sum_{S:\theta_S>0}\Tr[(\tau_S-\sigma_S)^2]\leq0 .
 \label{eq:zerodistance}
\end{equation}
Each squared distance vanishes, so $\tau_S=\sigma_S$ whenever $\theta_S>0$. The distribution giving $\tau$ is precisely the common distribution in \eqref{eq:mixtures} that yields \eqref{eq:marg}.
\end{proof}

\paragraph{Choosing the parameter.}
Which ensemble in Lemma~\ref{lem:paired} should we use at a given communication rate $q\geq0$? We relate the choice of $s$ in \eqref{eq:exponent} to the entropy differences of the states in \eqref{eq:tuple}. With $H(S)_\sigma\defeq-\Tr[\sigma_S\logb\sigma_S]$, the relevant differences are defined as
\begin{equation}
 \pa\defeq H(C')_\sigma-H(AC)_\sigma,\qquad
 \pb\defeq H(A'B')_\sigma-H(B)_\sigma,\qquad
 \Delta\defeq\pb-\pa .
 \label{eq:delta}
\end{equation}
How is $\Delta$ related to the conditional mutual information? If we take the four states to be the corresponding marginals of $\psi_{RABC}$, then $H(AC)_\psi=H(RB)_\psi$ and $H(C)_\psi=H(RAB)_\psi$ by purity. Substituting into \eqref{eq:delta} gives $\Delta=I(R;A|B)_\psi$ by \eqref{eq:threshold}. In the optimization in \eqref{eq:L}, however, we choose the four states independently. For any minimizing tuple at $0<s<1$, the quantity $\Delta$ is the slope $c_\psi'(s)$, as we show in Section~\ref{sec:structural} after \eqref{eq:derivative}. The right derivative at zero is $I(R;A|B)_\psi$, since $c_\psi(0)=0$ and $c_\psi(s)/s$ tends to $I(R;A|B)_\psi$ by \eqref{eq:renyi} and \eqref{eq:introlimits}.

To keep all four marginal conditions, restrict $s$ to $[\epsilon,1-\epsilon]$ for $0<\epsilon<1/2$. Recall that the objective $\Phi(s,X)$ defined in \eqref{eq:phi} has minimum $\logb L_s(\psi)$ for fixed $s$. By \eqref{eq:c},
\begin{equation}
 c_\psi(s)-2sq=-2\min_X\{\Phi(s,X)+sq\}.
 \label{eq:jointmin}
\end{equation}
Thus maximizing the left side over the interval amounts to jointly minimizing $\Phi(s,X)+sq$ over $s$ and $X$. The compactness argument for \eqref{eq:L} applies uniformly on this interval, so the minimum is attained. Choose a minimizer with $X_S=\sigma_S^{\theta_S(s)}$.

Vary $s$ while holding $X$ fixed. This is allowed because the normalization terms in \eqref{eq:phi} already account for the change in the trace constraint. Only these terms and $sq$ vary. For a positive definite operator $Y$ and $\theta>0$, set $Z\defeq\Tr[Y^{1/\theta}]$ and $\rho\defeq Y^{1/\theta}/Z$. Differentiating $\theta\logb Z$ gives
\begin{equation}
 \frac{\dd}{\dd\theta}\logb\norm Y_{1/\theta}
 =\logb Z-\frac{1}{\theta}\Tr[\rho\logb Y]=-\Tr[\rho\logb\rho]=H(\rho).
 \label{eq:Hder}
\end{equation}
By \eqref{eq:theta} the slope of $\theta_S(s)$ is $+1$ for $C',B$ and $-1$ for $AC,A'B'$. By \eqref{eq:delta} and \eqref{eq:Hder} the derivative of $\Phi(s,X)+sq$ at the minimizer is $q+(\pa-\pb)/2=q-\Delta/2$. This derivative is nonnegative at a left endpoint minimum and nonpositive at a right endpoint minimum. Thus
\begin{equation}
 \Delta\leq2q\ \text{at }s=\epsilon,\qquad
 \Delta=2q\ \text{in the interior},\qquad
 \Delta\geq2q\ \text{at }s=1-\epsilon.
 \label{eq:balance}
\end{equation}
Why does the difference $\Delta$ enter here? In Section~\ref{sec:signs} we will see that the two bounds on Alice's map balance at $\Fin/\Fout=M2^{n\pa}$, while those on Bob's map balance at $\Fin/\Fout=2^{n\pb}/M$. For $M=\Mt$ these ratios agree to leading exponential order precisely when $\Delta=2q$.

\section{Constructing the protocol}\label{sec:code}
How can Alice and Bob use the pairs of singular vectors in \eqref{eq:pairs} without communicating the index $i$? We first project the vectors onto typical subspaces of the four states in \eqref{eq:marg}. We use the projected vectors to construct pairs of local maps. We then combine all of Alice's maps into one encoder and all of Bob's maps into one decoder. The key step is to use the same random sign for the two maps of each pair.

\subsection{Keeping the overlap on typical subspaces}\label{sec:typical}
By \eqref{eq:pairs}, the overlap $\bra{v_i}T_s(\sigma)\ket{u_i}$ is $L_s(\psi)$ for every pair at the optimum. For $n$ copies this gives $L_s(\psi)^n$, which can be exponentially small. To control the \emph{relative} change in this overlap under projection, we first normalize the weighted matrix in \eqref{eq:T} so that the overlap is one.

Fix $0<s<1$ and a tuple $\sigma$ as in \eqref{eq:tuple}. The largest singular value and the normalized matrix are defined as
\begin{equation}
 \Lambda\defeq\mnorm{T_s(\sigma)},\qquad
 \widehat T_s(\sigma)\defeq T_s(\sigma)/\Lambda .
 \label{eq:normalizedT}
\end{equation}
Suppose that \eqref{eq:pairs}--\eqref{eq:marg} hold with $\Lambda$ in place of $L_s(\psi)$. Lemma~\ref{lem:paired} supplies such pairs at a minimum. We allow this generality because in Section~\ref{sec:line} we use the same construction to test whether a proposed tuple is optimal.

For a string $\mathbf i=(i_1,\ldots,i_n)$, the probability and the pair of vectors are defined as
\begin{equation}
 p_{\mathbf i}\defeq\prod_{j=1}^n p_{i_j},\qquad
 \ket{u_{\mathbf i}}\defeq\bigotimes_{j=1}^n\ket{u_{i_j}},\qquad
 \ket{v_{\mathbf i}}\defeq\bigotimes_{j=1}^n\ket{v_{i_j}} .
 \label{eq:strings}
\end{equation}
In particular, $\widehat T_s(\sigma)^{\otimes n}\ket{u_{\mathbf i}}=\ket{v_{\mathbf i}}$ for every string.

By \eqref{eq:mixtures}, the ensemble averages are $\omega_{\Alice}^{\otimes n}$ and $\nu_{\Bob}^{\otimes n}$. Their marginals in \eqref{eq:marg} are now the product states defined as
\begin{equation}
 \wt S\defeq\sigma_S^{\otimes n},\qquad S\in\qgset=\{AC,C',B,A'B'\}.
 \label{eq:productweights}
\end{equation}
For each $S$ let $P_S$ project onto the eigenspaces of $\wt S$ with eigenvalues $\gamma$ satisfying
\begin{equation}
 \left|-\frac1n\logb\gamma-H(S)_\sigma\right|\leq n^{-1/3}.
 \label{eq:typical}
\end{equation}
The probability of falling outside the typical subspace is defined as $\varepsilon_S\defeq1-\Tr[P_S\wt S]$. To estimate it, observe that measuring each copy in an eigenbasis of $\sigma_S$ gives each eigenvector with probability equal to its eigenvalue. Thus $-(1/n)\logb\gamma$ is the average of $n$ independent random variables of mean $H(S)_\sigma$ and finite variance. By Chebyshev's inequality, $\varepsilon_S=O(n^{-1/3})$.

The two joint projectors are defined as $P\defeq P_{AC}\otimes P_{C'}$ and $Q'\defeq P_B\otimes P_{A'B'}$. We claim that the average overlap after both projections satisfies
\begin{equation}
 z_n\defeq\sum_{\mathbf i}p_{\mathbf i}
 \bra{v_{\mathbf i}}Q'\widehat T_s(\sigma)^{\otimes n}P\ket{u_{\mathbf i}}=1+o(1).
 \label{eq:z}
\end{equation}
To prove \eqref{eq:z}, first consider the average squared norm discarded by Alice's projection. Since $I-P\leq(I-P_{AC})\otimes I+I\otimes(I-P_{C'})$, we find that
\begin{align}
 \sum_{\mathbf i}p_{\mathbf i}\norm{(I-P)\ket{u_{\mathbf i}}}^2
 &=\Tr[(I-P)\omega_{\Alice}^{\otimes n}]\label{eq:discardtrace}\\
 &\leq\Tr[(I-P_{AC})\wt{AC}]+\Tr[(I-P_{C'})\wt{C'}]\label{eq:discardmarg}\\
 &=\varepsilon_{AC}+\varepsilon_{C'} .
 \label{eq:discard}
\end{align}
The inequality uses the marginals in \eqref{eq:productweights}. Applying the same argument to $\nu_{\Bob}^{\otimes n}$ gives
\begin{equation}
 \sum_{\mathbf i}p_{\mathbf i}\norm{(I-Q')\ket{v_{\mathbf i}}}^2
 \leq\varepsilon_B+\varepsilon_{A'B'} .
 \label{eq:discardB}
\end{equation}
To see how the two projections change the overlap, we use the identity
\begin{equation}
 \widehat T_s(\sigma)^{\otimes n}-Q'\widehat T_s(\sigma)^{\otimes n}P
 =\widehat T_s(\sigma)^{\otimes n}(I-P)+(I-Q')\widehat T_s(\sigma)^{\otimes n}P .
 \label{eq:insert}
\end{equation}
Take the matrix element of \eqref{eq:insert} between $\bra{v_{\mathbf i}}$ and $\ket{u_{\mathbf i}}$. The first term on the left gives the unprojected overlap of one. Since both $\widehat T_s(\sigma)^{\otimes n}$ and $P$ are contractions, the Cauchy--Schwarz inequality bounds the magnitudes of the two terms on the right by the respective discarded norms. Averaging and applying the Cauchy--Schwarz inequality to each average gives
\begin{align}
 |1-z_n|&\leq\sum_{\mathbf i}p_{\mathbf i}
 \left(\norm{(I-P)\ket{u_{\mathbf i}}}+\norm{(I-Q')\ket{v_{\mathbf i}}}\right)\label{eq:overlapmean}\\
 &\leq\sqrt{\varepsilon_{AC}+\varepsilon_{C'}}
              +\sqrt{\varepsilon_B+\varepsilon_{A'B'}}\longrightarrow0 ,
 \label{eq:overlaperror}
\end{align}
where the last inequality follows from \eqref{eq:discard} and \eqref{eq:discardB}. This proves \eqref{eq:z} even though the individual projected overlaps can be complex.

\subsection{From projected vectors to local maps}\label{sec:projectedmaps}
To return to the overlap with $G^{\otimes n}$, we incorporate the four inverse powers in \eqref{eq:T} into the local maps. In eigenbases of the four states, the filters are defined as
\begin{equation}
 D_{S,n}\defeq\wt S^{-\theta_S/2}P_S,\qquad S\in\qgset ,
 \label{eq:projectedweights}
\end{equation}
where $\wt S$ is the product state in \eqref{eq:productweights}, $P_S$ is its typical projector from \eqref{eq:typical}, and $\theta_S\defeq\theta_S(s)$ is given in \eqref{eq:theta}. For maps $U_{\mathbf i}\colon A^n C^n\to(C')^n$ and $V_{\mathbf i}\colon B^n\to(A')^n(B')^n$, the entry vectors in the convention of \eqref{eq:vec} are defined as follows.
\begin{align}
 \operatorname{vec}(U_{\mathbf i})&\defeq
 \sqrt{p_{\mathbf i}}\,(D_{AC,n}\otimes D_{C',n})\ket{u_{\mathbf i}},\label{eq:mapsA}\\
 \overline{\operatorname{vec}(V_{\mathbf i})}&\defeq
 \sqrt{p_{\mathbf i}}\,(D_{B,n}\otimes D_{A'B',n})\ket{v_{\mathbf i}} .
 \label{eq:mapsB}
\end{align}
Each $P_S$ commutes with $\wt S$. Consequently, \eqref{eq:T} and \eqref{eq:projectedweights} give
\begin{equation}
 (D_{B,n}\otimes D_{A'B',n})G^{\otimes n}(D_{AC,n}\otimes D_{C',n})=Q'T_s(\sigma)^{\otimes n}P .
 \label{eq:weightedproduct}
\end{equation}
Substituting \eqref{eq:mapsA} and \eqref{eq:mapsB} and using $T_s(\sigma)=\Lambda\widehat T_s(\sigma)$ from \eqref{eq:normalizedT}, we obtain
\begin{equation}
 \sum_{\mathbf i}\operatorname{vec}(V_{\mathbf i})^\T
                 G^{\otimes n}\operatorname{vec}(U_{\mathbf i})=\Lambda^n z_n .
 \label{eq:retained}
\end{equation}

Equation~\eqref{eq:retained} connects the singular vectors to the protocol. Each summand has exactly the form $v^\T G u$ in \eqref{eq:bilinear} for $n$ copies. The conjugation in \eqref{eq:mapsB} converts the transpose into the bra in \eqref{eq:z}. By \eqref{eq:overlaperror}, the sum divided by $\Lambda^n$ tends to one. How can Alice and Bob reproduce this sum using blocks of a single encoder and decoder as in \eqref{eq:amp}, without sending $\mathbf i$? We first bound the sizes of the maps and then combine them.

\paragraph{How large are the local maps?}
We apply the definitions in \eqref{eq:RA}--\eqref{eq:RB} to the maps in \eqref{eq:mapsA}--\eqref{eq:mapsB} with $j=\mathbf i$ and $a_j=b_j=1$. To indicate the dependence on $n$, the four sums of squares are defined as
\begin{align}
 \Gamma_{AC}^{(n)}&\defeq\sum_{\mathbf i}(U_{\mathbf i}^\dagger U_{\mathbf i})^\T,&
 \Gamma_{C'}^{(n)}&\defeq\sum_{\mathbf i}U_{\mathbf i}U_{\mathbf i}^\dagger,\label{eq:copiesA}\\
 \Gamma_B^{(n)}&\defeq\sum_{\mathbf i} V_{\mathbf i}^\dagger V_{\mathbf i},&
 \Gamma_{A'B'}^{(n)}&\defeq\sum_{\mathbf i}(V_{\mathbf i} V_{\mathbf i}^\dagger)^\T .
 \label{eq:copiesB}
\end{align}
Consider Alice's input. By the partial trace identity in \eqref{eq:partialU} and the definition in \eqref{eq:mapsA},
\begin{align}
 \Gamma_{AC}^{(n)}
 &=\Tr_{(C')^n}\!\left[\sum_{\mathbf i}\operatorname{vec}(U_{\mathbf i})
             \operatorname{vec}(U_{\mathbf i})^\dagger\right]\label{eq:gramvec}\\
 &=\Tr_{(C')^n}\!\left[(D_{AC,n}\otimes D_{C',n})\omega_{\Alice}^{\otimes n}
                   (D_{AC,n}\otimes D_{C',n})\right]\label{eq:gramprod}\\
 &=D_{AC,n}\Tr_{(C')^n}\!\left[(I\otimes D_{C',n}^2)\omega_{\Alice}^{\otimes n}
                   \right]D_{AC,n}.
 \label{eq:gramstep}
\end{align}
In \eqref{eq:gramprod} we used $\sum_{\mathbf i}p_{\mathbf i}\proj{u_{\mathbf i}}=\omega_{\Alice}^{\otimes n}$ from \eqref{eq:mixtures} and \eqref{eq:strings}. In \eqref{eq:gramstep} we took $D_{AC,n}$ outside the partial trace and used cyclicity on the traced system $(C')^n$.

In an eigenbasis of $D_{C',n}^2$, the partial trace in \eqref{eq:gramstep} sums the positive semidefinite diagonal blocks of $\omega_{\Alice}^{\otimes n}$, each multiplied by the corresponding eigenvalue. Replacing each eigenvalue by the largest one gives
\begin{align}
 \Gamma_{AC}^{(n)}
 &\leq\mnorm{D_{C',n}^2}D_{AC,n}\Tr_{(C')^n}[\omega_{\Alice}^{\otimes n}]D_{AC,n}\label{eq:gramlargest}\\
 &=\mnorm{D_{C',n}^2}D_{AC,n}\wt{AC}D_{AC,n}\label{eq:grammarg}\\
 &=\mnorm{D_{C',n}^2}P_{AC}\wt{AC}^s .
 \label{eq:gramineq}
\end{align}
Equation~\eqref{eq:grammarg} uses $\omega_{AC}=\sx$ in \eqref{eq:marg}. For \eqref{eq:gramineq}, the two factors of $D_{AC,n}$ in \eqref{eq:projectedweights} leave the power $1-\theta_{AC}=s$ of $\wt{AC}$.

For Alice's output, take the partial trace over $A^n C^n$ of the operator inside the brackets in \eqref{eq:gramprod}. For Bob, use the outer products of the conjugated entry vectors in \eqref{eq:mapsB} and the marginals of $\nu_{\Bob}^{\otimes n}$. The same diagonal block estimate gives
\begin{align}
 \Gamma_{C'}^{(n)}&\leq\mnorm{D_{AC,n}^2}P_{C'}\wt{C'}^{1-s},\label{eq:gramCprime}\\
 \Gamma_B^{(n)}&\leq\mnorm{D_{A'B',n}^2}P_B\wt B^{1-s},\label{eq:gramBinput}\\
 \Gamma_{A'B'}^{(n)}&\leq\mnorm{D_{B,n}^2}P_{A'B'}\wt{A'B'}^s .
 \label{eq:gramBoutput}
\end{align}
To evaluate all four estimates, recall from \eqref{eq:typical} that $2^{-nH(S)_\sigma-n^{2/3}}\leq\gamma\leq 2^{-nH(S)_\sigma+n^{2/3}}$ on $P_S$. The lower bound controls the inverse power in \eqref{eq:projectedweights}, and the upper bound controls the remaining positive power. Thus
\begin{align}
 \mnorm{D_{S,n}^2}&\leq 2^{\theta_S(nH(S)_\sigma+n^{2/3})},\label{eq:inversepower}\\
 P_S\wt S^{1-\theta_S}&\leq 2^{-(1-\theta_S)(nH(S)_\sigma-n^{2/3})}P_S .
 \label{eq:twopowers}
\end{align}
For example, the scalar factor bounding $\Gamma_{AC}^{(n)}$ in \eqref{eq:gramineq} is at most $2^{s(nH(C')_\sigma+n^{2/3})}2^{-s(nH(AC)_\sigma-n^{2/3})}=2^{ns\pa+2sn^{2/3}}$. Using the entropy differences $\pa,\pb$ in \eqref{eq:delta} and the common upper bound $2n^{2/3}$ on the correction to each exponent, we obtain
\begin{align}
 \Gamma_{AC}^{(n)}&\leq 2^{ns\pa+2n^{2/3}}P_{AC},&
 \Gamma_{C'}^{(n)}&\leq 2^{-n(1-s)\pa+2n^{2/3}}P_{C'},\label{eq:gramA}\\
 \Gamma_B^{(n)}&\leq 2^{n(1-s)\pb+2n^{2/3}}P_B,&
 \Gamma_{A'B'}^{(n)}&\leq 2^{-ns\pb+2n^{2/3}}P_{A'B'} .
 \label{eq:gramB}
\end{align}

\subsection{Turning the pairs into one encoder and one decoder}\label{sec:signs}
If Alice and Bob simply added their maps in \eqref{eq:mapsA}--\eqref{eq:mapsB}, the overlap would include terms pairing $U_{\mathbf i}$ with $V_{\mathbf j}$ for $\mathbf i\ne\mathbf j$. To cancel these terms in expectation, we multiply both maps of each pair by a common random sign. We do this independently at every triple of indices in \eqref{eq:blocks}. At the end, we fix one choice of signs for the whole protocol.

Take $M=\Mt$ from \eqref{eq:rate}. In \eqref{eq:schmidt} use a maximally entangled state $\chi$ of Schmidt rank $\Fin$ and a maximally entangled testing vector $\ket\zeta$ of Schmidt rank $\Fout$. The latter imposes no entanglement requirement on the output. We initially leave $\Fin$ and $\Fout$ free and choose them below to control the norms of the two maps.

For $1\leq k\leq\Fin$, $1\leq\ell\leq\Fout$, $1\leq m\leq M$, and each string $\mathbf i$ of \eqref{eq:strings}, draw independent uniform signs $\eta_{k\ell m\mathbf i}\in\{-1,1\}$. The blocks of $U,V$ in \eqref{eq:blockmaps} are defined as
\begin{equation}
 U_{\ell m,k}\defeq\frac{\sum_{\mathbf i}\eta_{k\ell m\mathbf i}U_{\mathbf i}}{\sqrt{\Fout M}},
 \qquad V_{\ell,km}\defeq\frac{\sum_{\mathbf i}\eta_{k\ell m\mathbf i}V_{\mathbf i}}{\sqrt{\Fin M}} .
 \label{eq:signs}
\end{equation}
At fixed $k,\ell,m$ we have $\E[\eta_{k\ell m\mathbf i}\eta_{k\ell m\mathbf j}]=\delta_{\mathbf i,\mathbf j}$. Inserting \eqref{eq:signs} into the amplitude of \eqref{eq:amp} therefore leaves only the matched pairs in expectation. Each triple contributes a factor $1/\sqrt{\Fin\Fout}$ from \eqref{eq:schmidt} and $1/(M\sqrt{\Fin\Fout})$ from \eqref{eq:signs}. Thus
\begin{align}
 \E\,\mathcal A_{G^{\otimes n}}(U,V)
 &=\frac{1}{\Fin\Fout M}\sum_{k,\ell,m}\sum_{\mathbf i}
     \operatorname{vec}(V_{\mathbf i})^\T G^{\otimes n}\operatorname{vec}(U_{\mathbf i})
     \label{eq:matched}\\
 &=\Lambda^n z_n ,
 \label{eq:mean}
\end{align}
where we counted the $\Fin\Fout M$ triples and applied \eqref{eq:retained}.

\paragraph{Normalizing the encoder and decoder.}
To obtain contractions from \eqref{eq:signs} we need to bound the two operator norms. For a sum $Y=\sum_j\eta_jY_j$ of fixed $a$-by-$b$ matrices with independent uniform signs, the quantity controlling this cost is defined as
\begin{equation}
 \gram(Y)\defeq\max\left\{\mnorm{\sum_jY_j^\dagger Y_j},\mnorm{\sum_jY_jY_j^\dagger}\right\}.
 \label{eq:variance}
\end{equation}
The matrix series bound of Tropp~\cite[Theorem~1.5]{Tropp} gives
\begin{equation}
 \E\mnorm Y^2\leq2(1+\ln(a+b))\,\gram(Y) .
 \label{eq:tropp}
\end{equation}
Indeed, for $\gram(Y)>0$ integrate the upper bound $\min\{1,(a+b)\exp[-x/(2\gram(Y))]\}$ on $\Prob\{\mnorm Y^2\geq x\}$ over $x\geq0$, splitting the integral at $x=2\gram(Y)\ln(a+b)$. For zero variance $Y=0$.

To apply \eqref{eq:variance} to $U$, observe that the coefficient of each sign in \eqref{eq:signs} has only one occupied block, $U_{\mathbf i}/\sqrt{\Fout M}$ at row $(\ell,m)$ and column $k$. Thus both sums in \eqref{eq:variance} are block diagonal. For a fixed input $k$, summing over $\ell,m$ cancels the denominator $\Fout M$, leaving $(\Gamma_{AC}^{(n)})^\T$ from \eqref{eq:copiesA}. For a fixed output $(\ell,m)$, summing over $k$ gives $\Fin\Gamma_{C'}^{(n)}/(\Fout M)$. For $V$ there are $\Fout$ blocks per input $(k,m)$ and $\Fin M$ blocks per output $\ell$ for each string, with denominator $\Fin M$ in the sums of squares. Using \eqref{eq:copiesB} and invariance of the operator norm under transposition, we obtain
\begin{align}
 \gram(U)&=\max\left\{\mnorm{\Gamma_{AC}^{(n)}},\frac{\Fin}{\Fout M}\mnorm{\Gamma_{C'}^{(n)}}\right\},\label{eq:blocksU}\\
 \gram(V)&=\max\left\{\frac{\Fout}{\Fin M}\mnorm{\Gamma_B^{(n)}},\mnorm{\Gamma_{A'B'}^{(n)}}\right\}.
 \label{eq:blocksV}
\end{align}

\paragraph{Choosing the Schmidt ranks.}
We can now see how the two ranks affect the normalization. Substituting \eqref{eq:gramA} into \eqref{eq:blocksU} gives
\begin{equation}
 \gram(U)\leq 2^{2n^{2/3}}
 \max\left\{2^{ns\pa},\frac{\Fin}{\Fout M}2^{-n(1-s)\pa}\right\}.
 \label{eq:rankmax}
\end{equation}
To make the two terms equal, the ratio of the ranks would have to satisfy
\begin{equation}
 \frac{\Fin}{\Fout}=M\frac{2^{ns\pa}}{2^{-n(1-s)\pa}}=M2^{n\pa}.
 \label{eq:ranktarget}
\end{equation}
To meet the integer constraints, the two ranks are defined as
\begin{equation}
 (\Fin,\Fout)\defeq
 \begin{cases}
 (\lceil M2^{n\pa}\rceil,1) &\text{if }M2^{n\pa}\geq1,\\
 (1,\lceil 2^{-n\pa}/M\rceil) &\text{if }M2^{n\pa}<1.
 \end{cases}
 \label{eq:rankchoice}
\end{equation}
For $x\geq1$, we have $x\leq\lceil x\rceil\leq2x$. Apply this inequality to the desired ratio in \eqref{eq:ranktarget} in the first case and to its reciprocal in the second. Thus
\begin{equation}
 \tfrac12 M2^{n\pa}\leq\Fin/\Fout\leq2M2^{n\pa}.
 \label{eq:ranks}
\end{equation}
Since $1\leq M\leq2^{nq}$, each rank is at most $2^{1+n(q+|\pa|)}$. The upper bound in \eqref{eq:ranks} and \eqref{eq:rankmax} give
\begin{equation}
 \gram(U)\leq 2^{ns\pa+2n^{2/3}+1}=2^{ns\pa+o(n)} .
 \label{eq:varU}
\end{equation}

For Bob, the lower bound in \eqref{eq:ranks} implies $\Fout/(\Fin M)\leq2^{1-n\pa}/M^2$. Inserting this bound and \eqref{eq:gramB} into \eqref{eq:blocksV} gives
\begin{align}
 \gram(V)&\leq 2^{2n^{2/3}}\max\left\{
      \frac{2^{1-n\pa}}{M^2}\,2^{n(1-s)\pb},2^{-ns\pb}\right\}\label{eq:bobmax}\\
 &=2^{-ns\pb+2n^{2/3}}\max\left\{2^{1+n\Delta-2\logb M},1\right\}\label{eq:bobexponent}\\
 &=2^{-ns\pb+n[\Delta-2q]_++o(n)} .
 \label{eq:varV}
\end{align}
Here $\Delta=\pb-\pa$ is defined in \eqref{eq:delta}, $[x]_+\defeq\max\{0,x\}$, and $\logb M=nq+O(1)$ by \eqref{eq:rate}. The two factors of $M$ occur because the message labels an output at Alice and an input at Bob. When $\Delta=2q$, \eqref{eq:varU} and \eqref{eq:varV} give $\gram(U)\gram(V)\leq2^{-2nsq+o(n)}$. Normalizing the maps thus recovers the factor $M^{2s}$ in \eqref{eq:one} on the exponential scale.

\paragraph{Fixing the signs.}
For each sign choice, divide $U,V$ by their respective operator norms and complete the contractions to channels as in \eqref{eq:complete}. If either vanishes, use arbitrary channels with the same resources. The largest fidelity among these finitely many protocols is denoted by $F_{\rm best}$. By \eqref{eq:completeamp} and bilinearity of \eqref{eq:amp}, every realization satisfies
\begin{equation}
 |\mathcal A_{G^{\otimes n}}(U,V)|\leq\sqrt{F_{\rm best}}\,\mnorm U\mnorm V .
 \label{eq:scaled}
\end{equation}
Taking absolute values in \eqref{eq:mean} gives $\Lambda^n|z_n|\leq\E|\mathcal A_{G^{\otimes n}}(U,V)|$. Apply \eqref{eq:scaled}, followed by Cauchy--Schwarz for the product $\mnorm U\mnorm V$, to obtain
\begin{equation}
 \Lambda^{2n}|z_n|^2\leq F_{\rm best}\,\E\mnorm U^2\,\E\mnorm V^2 .
 \label{eq:CS}
\end{equation}
This argument allows the two norms to be correlated through the signs. Alice and Bob can fix a choice attaining $F_{\rm best}$ in advance, so they need no shared randomness.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Fix $q\geq0$ and $0<\epsilon<1/2$. Choose a joint optimizer on $[\epsilon,1-\epsilon]$ as in \eqref{eq:balance}, so that $\Lambda=L_s(\psi)$. The local dimensions per copy are fixed, and both ranks in \eqref{eq:rankchoice} grow at most exponentially in $n$. Thus the factor $2(1+\ln(a+b))$ in \eqref{eq:tropp} is $O(n)$ for both maps. Since the protocol attaining $F_{\rm best}$ starts with maximally entangled assistance, substituting \eqref{eq:tropp}, \eqref{eq:varU}, and \eqref{eq:varV} into \eqref{eq:CS} gives
\begin{equation}
 F_n^\star(q)\geq F_{\rm best}\geq L_s(\psi)^{2n}|z_n|^2\,2^{ns\Delta-n[\Delta-2q]_++o(n)} .
 \label{eq:codefidelity}
\end{equation}
Now $z_n\to1$ by \eqref{eq:overlaperror}. Taking logarithms and recalling $c_\psi(s)=-2\logb L_s(\psi)$ from \eqref{eq:c}, we obtain
\begin{align}
 \limsup_{n\to\infty}-\frac1n\logb F_n^\star(q)
 &\leq c_\psi(s)-s\Delta+[\Delta-2q]_+\label{eq:upper}\\
 &=c_\psi(s)-2sq+s[2q-\Delta]_++(1-s)[\Delta-2q]_+ .
 \label{eq:loss}
\end{align}
By \eqref{eq:balance}, both positive parts vanish in the interior. At $s=\epsilon$ only the first can contribute, and at $s=1-\epsilon$ only the second can contribute. In either case the coefficient of the remaining term is $\epsilon$. By \eqref{eq:delta} the sum of the last two terms is at most $\epsilon(2q+\sum_{S\in\qgset}\logb|S|)$. We can now take $\epsilon\downarrow0$ after taking $n\to\infty$ at fixed $\epsilon$. The first two terms in \eqref{eq:loss} are at most $\sup_{0<s<1}\{c_\psi(s)-2sq\}$. This proves the matching bound to \eqref{eq:strong}. The argument also applies to the supremum restricted to maximally entangled assistance, since it lies between $F_{\rm best}$ and $F_n^\star(q)$ in \eqref{eq:codefidelity}. Finally, \eqref{eq:renyi} gives the R\'enyi formula in \eqref{eq:alphaexp}. This concludes the proof.
\end{proof}

\section{From recovery to conditional mutual information}\label{sec:limits}
We now explain why recovery and the communication threshold arise at the two endpoints of the interval of orders in \eqref{eq:alphaexp}.

\begin{theorem}[Properties of the R\'enyi conditional mutual information]\label{thm:limits}
For every pure state $\psi_{RABC}$, the quantity $\CMI{\alpha}$ in \eqref{eq:renyi} is nondecreasing in $\alpha\in(1/2,1)$. For an independent pure state $\varphi_{R_1 A_1 B_1 C_1}$ and each such $\alpha$, it satisfies
\begin{equation}
 I_\alpha(RR_1;AA_1|BB_1)_{\psi\otimes\varphi}
 =\CMI{\alpha}+I_\alpha(R_1;A_1|B_1)_\varphi .
 \label{eq:iaadd}
\end{equation}
With the fidelity of recovery defined in \eqref{eq:rec} and the conditional mutual information in \eqref{eq:threshold}, we have
\begin{align}
 \lim_{\alpha\downarrow1/2}\CMI{\alpha}
 &=-\logb\Rec(A;R|B)_\psi,\label{eq:half}\\
 \lim_{\alpha\uparrow1}\CMI{\alpha}
 &=I(R;A|B)_\psi.\label{eq:oneend}
\end{align}
In particular,
\begin{equation}
 -\logb\Rec(A;R|B)_\psi\leq\CMI{\alpha}\leq I(R;A|B)_\psi .
 \label{eq:sandwich}
\end{equation}
\end{theorem}

\subsection{Using the converse a second time}\label{sec:line}
The bound in Lemma~\ref{lem:holder} applies to the maps in \eqref{eq:mapsA}--\eqref{eq:mapsB} before combining them with random signs. Applying it at a different parameter gives a useful test for optimal weights.

\begin{lemma}[A sufficient condition for optimality]\label{lem:line}
Let $\psi_{RABC}$ be pure, let $0<s<1$, and let $\sigma$ be a tuple of four states as in \eqref{eq:tuple}. Let $\Lambda$ be the largest singular value of $T_s(\sigma)$ as in \eqref{eq:normalizedT}. Suppose that there is a finite probability distribution on pairs of unit singular vectors satisfying \eqref{eq:pairs}--\eqref{eq:marg} with $\Lambda$ in place of $L_s(\psi)$. Then $\sigma$ attains the minimum $L_s(\psi)$ in \eqref{eq:L}. Moreover, with $c_\psi$ defined in \eqref{eq:c} and $\Delta$ the entropy difference of $\sigma$ in \eqref{eq:delta},
\begin{equation}
 c_\psi(r)\leq c_\psi(s)+(r-s)\Delta,\qquad 0\leq r\leq1 .
 \label{eq:line}
\end{equation}
\end{lemma}
\begin{proof}
Construct the local maps in \eqref{eq:mapsA}--\eqref{eq:mapsB} from the assumed pairs at $s$. The overlap in \eqref{eq:retained} is then $\Lambda^n z_n$. Apply \eqref{eq:holder} at $r$ to this overlap with all $a_j=b_j=1$ and tensor powers of minimizing states at $r$. Each trace is bounded by the norm of the corresponding operator $\Gamma_S^{(n)}$ in \eqref{eq:copiesA}--\eqref{eq:copiesB}. Indeed, $\Tr[\tau\Gamma]\leq\mnorm\Gamma$ for every state $\tau$ and positive semidefinite operator $\Gamma$, even if they do not commute. The maps and their bounds in \eqref{eq:gramA}--\eqref{eq:gramB} remain fixed at $s$. We raise these bounds to the powers $\theta_S(r)$ in \eqref{eq:holder}. The exponents from Alice sum to $n[(1-r)s-r(1-s)]\pa=n(s-r)\pa$. Bob contributes $n(r-s)\pb$. Thus
\begin{equation}
 \Lambda^{2n}|z_n|^2\leq L_r(\psi)^{2n}\,2^{n(r-s)\Delta+o(n)} .
 \label{eq:support}
\end{equation}
At $r=s$ take $n$th roots and use \eqref{eq:z} and \eqref{eq:overlaperror} to get $\Lambda\leq L_s(\psi)$, proving optimality. For general $r$, substitute $\Lambda=L_s(\psi)$ into \eqref{eq:support}, take the logarithm, and divide by $n$. Since $\logb|z_n|/n\to0$, using \eqref{eq:c} gives \eqref{eq:line}.
\end{proof}

By Lemma~\ref{lem:paired}, $c_\psi$ has the upper supporting line \eqref{eq:line} at every interior point, so it is concave. Also, the product of two optimizing tuples and the product of their paired ensembles satisfy the hypotheses of Lemma~\ref{lem:line} for the product source. Indeed, the weighted matrices tensor together, their largest singular values multiply, and the four marginal identities tensor together. By Lemma~\ref{lem:line} this product tuple minimizes the norm even among joint weights on the two sources. Thus $L_s(\psi\otimes\varphi)=L_s(\psi)L_s(\varphi)$, which gives \eqref{eq:iaadd} by \eqref{eq:c} and \eqref{eq:renyi}.

\subsection{Interpreting the two endpoints}\label{sec:uhlmann}
At either endpoint, two of the four weights disappear from \eqref{eq:T}. The two remaining marginal conditions are exactly the conditions for a pair of isometries.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:limits}]
We use Lemma~\ref{lem:paired} at an endpoint $e\in\{0,1\}$ with the active weights. Make the maps $U_i,V_i$ of \eqref{eq:mapsA}--\eqref{eq:mapsB} for one copy, with all projections equal to the identity and $s=e$. The singular vector equations give
\begin{equation}
 \sum_i\operatorname{vec}(V_i)^\T G\operatorname{vec}(U_i)=L_e(\psi).
 \label{eq:endamp}
\end{equation}
At $e=1$ the only inverse square roots are on $C'$ and $B$. In the corresponding eigenbases, \eqref{eq:marg} gives
\begin{equation}
 \sum_i U_i U_i^\dagger=\se^{-1/2}\omega_{C'}\se^{-1/2}=I_{C'},\qquad
 \sum_i V_i^\dagger V_i=\sy^{-1/2}\nu_B\sy^{-1/2}=I_B .
 \label{eq:isometries}
\end{equation}
Conversely, every family satisfying \eqref{eq:isometries} has absolute overlap in \eqref{eq:endamp} at most $L_1(\psi)$ by \eqref{eq:holder}.

Let $J$ have orthonormal basis $(\ket i)_i$. By \eqref{eq:isometries}, we obtain two isometries, defined as
\begin{equation}
 V\defeq\sum_i V_i\otimes\ket i\colon B\to A'B'J,\qquad
 U^\dagger\defeq\sum_i U_i^\dagger\otimes\ket i\colon C'\to ACJ .
 \label{eq:recoveriso}
\end{equation}
For fixed $V$ in \eqref{eq:recoveriso}, the recovery channel is defined as $\mathcal R_V(X)\defeq\Tr_J[VXV^\dagger]$. Applying $V$ to $\ket\psi_{RABC}$ gives a purification of $(\operatorname{id}_R\otimes\mathcal R_V)(\psi_{RB})$. Applying $U^\dagger$ to $\ket\psi_{RA'B'C'}$ gives a purification of the target marginal $\psi_{RA'B'}$ on the same spaces. In both cases $ACJ$ purifies $RA'B'$. The inner product of these purifications is the sum in \eqref{eq:endamp}, because contracting the two copies of the index of $J$ pairs $U_i$ with $V_i$ in \eqref{eq:local}.

If necessary, pad both isometries with zeros so that $|J|\geq\max\{|B|\,|A'B'|,|C'|\,|AC|\}$. These products bound the Kraus ranks in the two recovery problems below. On the support in \eqref{eq:spaces}, $C'$ is a minimal purifying system for $\psi_{RA'B'}$. Every purification on $ACJ$ therefore arises from an isometry on $C'$. Uhlmann's theorem~\cite{Uhlmann}, in the form of~\cite[Theorem~6.8 and Eq.~(6.2.28)]{KLW}, gives
\begin{equation}
 \max_{U^\dagger\colon C'\to ACJ\ \mathrm{isometric}}
 |\bra\psi_{RA'B'C'} U V\ket\psi_{RABC}|^2
 =F\!\left(\psi_{RA'B'},(\operatorname{id}_R\otimes\mathcal R_V)(\psi_{RB})\right).
 \label{eq:uhlmann}
\end{equation}
We can restrict the input of a recovery channel to $\supp\psi_B$ because the input state has this support on $B$. Conversely, a channel on the support extends to the full space by projecting onto the support and preparing a fixed state on the complementary outcome. We may also restrict its output to $\supp\psi_{A'B'}$ as in \eqref{eq:spaces}. Indeed, the channel that projects onto this support and replaces the complement by a state inside it fixes the target and cannot decrease fidelity. Maximizing \eqref{eq:uhlmann} over $V$ and using \eqref{eq:endamp}--\eqref{eq:isometries} therefore gives $L_1(\psi)^2=\Rec(A;R|B)_\psi$ by \eqref{eq:rec}.

\paragraph{Duality of fidelity of recovery.}
What happens if we reverse the order of optimization in \eqref{eq:uhlmann}? Fix the isometry $U^\dagger\colon C'\to ACJ$ and consider the recovery channel defined as $\mathcal R_{U^\dagger}(X)\defeq\Tr_J[U^\dagger XU]$. It recovers $A$ from $C'$ instead of $B$. Now $A'B'J$ purifies the recovered state on $RAC$, and $B$ is a minimal purifying system for the target $\psi_{RAC}$. Maximizing over $V\colon B\to A'B'J$ thus gives the fidelity for this second recovery channel by Uhlmann's theorem. Taking $J$ large enough for both optimizations gives
\begin{equation}
 \Rec(A;R|B)_\psi
 =\max_{V,U^\dagger}
 |\bra\psi_{RA'B'C'}UV\ket\psi_{RABC}|^2
 =\Rec(A;R|C)_\psi .
 \label{eq:duality}
\end{equation}
Here we identify $C'$ with $C$ and can restrict the recovered system $AC$ to $\supp\psi_{AC}$ by the same projection argument as above.

Equation~\eqref{eq:duality} is the duality of fidelity of recovery proved by Seshadreesan and Wilde~\cite[Proposition~7]{SW}. Cooney et al.~\cite[Eqs.~(10)--(15)]{CHMOSWW} used this same optimization over two isometries to identify the maximum acceptance probability of their four-message quantum interactive proof with $\Rec(A;R|B)_\psi$. Their $A,B,C,D,F$ correspond to our $A,R,B,C,J$, respectively. Fixing their input $\ket0_E$ gives our $V$, and contracting with their test vector $\ket\varphi_G$ gives our $U$. Here Lemma~\ref{lem:paired} supplies isometries attaining the common value $L_1(\psi)^2$ through \eqref{eq:endamp}--\eqref{eq:recoveriso}.

\paragraph{The endpoint $s=0$.} At $e=0$ the active marginals instead give $\sum_i U_i^\dagger U_i=I_{AC}$ and $\sum_i V_iV_i^\dagger=I_{A'B'}$. Thus $\sum_i U_i\otimes\ket i$ and $\sum_i V_i^\dagger\otimes\ket i$ are isometries from $AC$ to $C'J$ and from $A'B'$ to $BJ$, respectively. Applying the first to the source and the second to the target gives two unit vectors on $RBC'J$. Their inner product in \eqref{eq:endamp} is at most one in magnitude. To attain one, let $J$ be a copy of $A$ and use the relabelings $\ket{a,c}\mapsto\ket{c,a}$ and $\ket{a',b'}\mapsto\ket{b',a'}$ on the full spaces. They give identical vectors on $RBC'J$. They restrict to the required isometries because $\supp\psi_{AC}\subseteq A\otimes\supp\psi_C$ and $\supp\psi_{A'B'}\subseteq A'\otimes\supp\psi_{B'}$. By \eqref{eq:holder} at $s=0$ their unit overlap is at most $L_0(\psi)$, proving $L_0(\psi)=1$.

\paragraph{Continuity at the endpoints.} Fixing any optimizer at $e$ in \eqref{eq:T} gives $\limsup_{s\to e}L_s(\psi)\leq L_e(\psi)$. For the reverse bound keep the maps attaining \eqref{eq:endamp} fixed. Apply \eqref{eq:holder} with $a_i=b_i=1$ and the optimizing states at $s$. The two operators $\Gamma_S$ in \eqref{eq:RA}--\eqref{eq:RB} active at $e$ are identities. The other two have exponent $|s-e|$. Hence
\begin{equation}
 L_e(\psi)^2\leq L_s(\psi)^2
 \left(\prod_{S:\,\theta_S(e)=0}\mnorm{\Gamma_S}\right)^{|s-e|}.
 \label{eq:continuity}
\end{equation}
The product is fixed, finite, and positive. Thus $\liminf_{s\to e}L_s(\psi)\geq L_e(\psi)$.

\paragraph{Monotonicity and the order-one limit.} Since $c_\psi(0)=0$ and $c_\psi(1)\geq0$, concavity gives $c_\psi(s)\geq0$. For $0<r<s$ the same concavity gives $c_\psi(r)\geq (r/s)c_\psi(s)$. Thus $c_\psi(s)/s$ is nonincreasing in $s$ and, by \eqref{eq:renyi}, nondecreasing in $\alpha=1/(1+s)$. At $\alpha\downarrow1/2$ its limit is $c_\psi(1)=-\logb\Rec(A;R|B)_\psi$. To identify the other limit, observe from \eqref{eq:exponent} that
\begin{equation}
 \Ex(q)>0\quad\Longleftrightarrow\quad
 2q<\sup_{0<s<1} c_\psi(s)/s=\lim_{s\downarrow0}c_\psi(s)/s .
 \label{eq:criterion}
\end{equation}
To see \eqref{eq:criterion}, a term $c_\psi(s)-2sq$ in \eqref{eq:exponent} is positive precisely when $c_\psi(s)/s>2q$. The supremum of these ratios is their limit at zero by monotonicity.

By the direct coding theorem~\cite[Theorem~1]{YD}, the exponent vanishes above the rate in \eqref{eq:threshold}. Below it, the exponential strong converse~\cite[Theorem~5]{BCT} gives a positive exponent. Their transferred system $C$ is our $A$, and we can take their final entanglement systems to be trivial. Choose their rate slack strictly between zero and $I(R;A|B)_\psi/2-q$. Sending the message in \eqref{eq:rate} takes at most $\lceil\logb\Mt\rceil\leq nq+1$ qubits, so this choice allows for rounding. For all sufficiently large $n$ the purified distance $\sqrt{1-F}$ then exceeds $1-2^{-cn}$ for some $c>0$, giving $F\leq 2^{1-cn}$. Thus the limit in \eqref{eq:criterion} is at most $2q$ for every $q>I(R;A|B)_\psi/2$ and strictly larger than $2q$ for every $0\leq q<I(R;A|B)_\psi/2$. It follows that the limit is $I(R;A|B)_\psi$, including the zero case by nonnegativity. This proves \eqref{eq:introlimits} and \eqref{eq:sandwich}.
\end{proof}

\section{Applications to quantum communication and decoupling}\label{sec:corollaries}
We now apply Theorem~\ref{thm:main} to other quantum information tasks and relate the resulting exponents to earlier work. Taking $B$, $C$, or both to be trivial gives state splitting, state merging, and blind quantum data compression, respectively. The connection between merging and decoupling~\cite{LYrel} then lets us answer the question of Li and Yao~\cite[Section~VII]{LYsc} about decoupling with a fixed reference marginal. We close the section by converting the quantum communication rate to a classical one.

Fix a state $\rho_{RA}$ and a purification $\psi_{RAD}$. If Alice holds $D$, transferring $A$ to Bob splits her share of the state. If Bob holds $D$, the transfer merges $A$ with his share. For both tasks we impose the communication constraint in \eqref{eq:rate}, with no free classical communication or feedback.

\subsection{State splitting when \texorpdfstring{$B$}{B} is trivial}\label{sec:splitting}
In state splitting~\cite[Section~3.6]{LWD}, Alice keeps $D$ and sends $A$ to Bob, who initially holds no share of the source. Set $C=D$ and take $B$ one dimensional in \eqref{eq:channels}. Write $F_n^{\rm split}(M)$ for the optimal fidelity in \eqref{eq:Fn} with this choice.

The specialization of \eqref{eq:renyi} to trivial $B$ can differ from the usual singly minimized sandwiched R\'enyi mutual information. To distinguish the two, define
\begin{equation}
 J_\alpha(R;A)_\rho\defeq I_\alpha(R;A|\varnothing)_\psi ,
 \label{eq:unconditioned}
\end{equation}
where $\varnothing$ denotes the trivial system. This definition is independent of the purification by invariance under isometries on $D$. A recovery channel with trivial input can only prepare a state on $A$. Thus \eqref{eq:introlimits} gives the endpoint values
\begin{equation}
 J_{1/2}(R;A)_\rho=-\logb\max_{\tau_A}F(\rho_{RA},\rho_R\otimes\tau_A),
 \qquad J_1(R;A)_\rho=I(R;A)_\rho .
 \label{eq:unconditionedlimits}
\end{equation}

\begin{corollary}[State splitting]\label{cor:split}
Let $\psi_{RAD}$ purify $\rho_{RA}$. Alice initially holds $AD$ and transfers $A$ to Bob, who has no side information. With $\Mt$, $F_n^{\rm split}(M)$, and $J_\alpha$ as in \eqref{eq:rate}, \eqref{eq:Fn} for trivial $B$, and \eqref{eq:unconditioned}, respectively, the strong converse exponent of state splitting with unrestricted preshared entanglement at rate $q\geq0$ is
\begin{equation}
 \lim_{n\to\infty}-\frac1n\logb F_n^{\rm split}(\Mt)
 =\sup_{1/2<\alpha<1}\frac{1-\alpha}{\alpha}
       \big[J_\alpha(R;A)_\rho-2q\big]
 \eqqcolon E_\rho(q).
 \label{eq:splitexp}
\end{equation}
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} with $B$ trivial and use \eqref{eq:unconditioned}.
\end{proof}

\paragraph{Comparison with R\'enyi mutual information.}
Several definitions of R\'enyi mutual information coincide at order one~\cite{Burri}. The singly minimized sandwiched version also agrees with $J_\alpha$ at order one half. To compare them at intermediate orders, recall the sandwiched R\'enyi divergence
\begin{equation}
 \widetilde D_\gamma(\xi\Vert\eta)\defeq
 \frac1{\gamma-1}\logb\Tr\!\left[
 \left(\eta^{(1-\gamma)/(2\gamma)}\xi\,\eta^{(1-\gamma)/(2\gamma)}\right)^\gamma\right]
 \label{eq:sd}
\end{equation}
for a state $\xi$, a positive semidefinite $\eta$, and $\gamma\in[1/2,1)\cup(1,\infty)$. The value is infinite for orthogonal supports or, when $\gamma>1$, if $\supp\xi\not\subseteq\supp\eta$. Inverse powers act on the support. Following Hayashi and Tomamichel~\cite[Eqs.~(3.4) and (3.6)]{HT}, set
\begin{align}
 \widetilde I_\gamma(\rho_{RA}\Vert W_R)
 &\defeq\inf_{\tau_A}\widetilde D_\gamma(\rho_{RA}\Vert W_R\otimes\tau_A),
 \label{eq:htgeneral}\\
 \widetilde I_\gamma^\downarrow(R;A)_\rho
 &\defeq\widetilde I_\gamma(\rho_{RA}\Vert\rho_R).
 \label{eq:htstandard}
\end{align}
Here $\tau_A$ is a state and $W_R$ can be any positive definite operator on $\supp\rho_R$. The equality at order one half follows from $\widetilde D_{1/2}=-\logb F$ and \eqref{eq:unconditionedlimits}.

\begin{proposition}[Comparison with sandwiched R\'enyi mutual information]\label{prop:j}
Let $1/2<\alpha<1$ and $\beta=\alpha/(2\alpha-1)$. For every state $\rho_{RA}$, with $J_\alpha$, $\widetilde D_\beta$, and $\widetilde I_\alpha$ defined in \eqref{eq:unconditioned}, \eqref{eq:sd}, and \eqref{eq:htgeneral}, respectively, we have
\begin{equation}
 J_\alpha(R;A)_\rho=
 \sup_{\omega_R}
 \left\{\widetilde I_\alpha(\rho_{RA}\Vert\omega_R)
          -\widetilde D_\beta(\rho_R\Vert\omega_R)\right\},
 \label{eq:jvar}
\end{equation}
where $\omega_R$ ranges over full-rank states on $\supp\rho_R$. In particular, with $\widetilde I_\alpha^\downarrow$ defined in \eqref{eq:htstandard},
\begin{equation}
 \widetilde I_\alpha^\downarrow(R;A)_\rho
 \leq J_\alpha(R;A)_\rho\leq I(R;A)_\rho .
 \label{eq:jcompare}
\end{equation}
Both inequalities are strict for pure states whose nonzero Schmidt probabilities are not all equal.
\end{proposition}
\begin{proof}
Set $s=(1-\alpha)/\alpha$ and $t=1-s=1/\beta$. We work on the marginal supports as in Section~\ref{sec:bases}. Write $\ket\psi=\sum_i\sqrt{p_i}\ket i_R\ket{e_i}_{AD}$ in a Schmidt basis and let $\Psi_{id,a}=\langle i,a,d|\psi\rangle$ in product bases. Then $\Psi\Psi^\dagger=\psi_{RD}$. In the input basis $\{\ket{e_i}\}$, \eqref{eq:G} gives $G_{a,id}=\sqrt{p_i}\,\overline{\Psi_{id,a}}$. Thus $G=\Psi^\dagger(\sqrt{\rho_R}\otimes I_D)$, and $\Psi^\dagger\Psi=\psi_A^\T$ is positive definite on the chosen support.

Identify the weight on $AD$ with a state $S$ on $R$ in the Schmidt basis. Write $T$ and $Z$ for the weights on $D'$ and $A'$. By \eqref{eq:T}--\eqref{eq:L},
\begin{align}
 L_s(\psi)^2 &=\inf_{S,T,Z}\mnorm{Z^{-t/2}H_{S,T}Z^{-t/2}}
              =\inf_{S,T}\norm{H_{S,T}}_\beta ,\label{eq:jweight}\\
 H_{S,T}&\defeq\Psi^\dagger
  \left(\sqrt{\rho_R}S^{-t}\sqrt{\rho_R}\otimes T^{-s}\right)\Psi .\label{eq:jH}
\end{align}
Here $H_{S,T}$ is positive definite because $\Psi$ has full column rank. To see the second equality in \eqref{eq:jweight}, observe that $H_{S,T}\leq cZ^t$ implies $\Tr H_{S,T}^{\beta}\leq c^\beta\Tr Z=c^\beta$ by eigenvalue monotonicity. Taking $Z$ proportional to $H_{S,T}^\beta$ attains the bound.

The positive definite operator $W_S$ is defined by $W_S^s=\sqrt{\rho_R}S^{-t}\sqrt{\rho_R}$. The nonzero eigenvalues of $H_{S,T}$ are those of
\begin{equation}
 (W_S^{s/2}\otimes T^{-s/2})\,\psi_{RD}\,(W_S^{s/2}\otimes T^{-s/2}),
\end{equation}
as follows by comparing $M^\dagger M$ and $MM^\dagger$ for $M=(W_S^{s/2}\otimes T^{-s/2})\Psi$. Since $(\beta-1)/\beta=s$, we obtain
\begin{equation}
 s^{-1}\logb\norm{H_{S,T}}_\beta
   =\widetilde D_\beta(\psi_{RD}\Vert W_S^{-1}\otimes T).
\end{equation}
Minimizing over $T$ gives \eqref{eq:htgeneral} for $\psi_{RD}$. As $1/\alpha+1/\beta=2$, the duality of Hayashi and Tomamichel~\cite[Lemma~6]{HT} gives
\begin{equation}
 J_\alpha(R;A)_\rho=-s^{-1}\logb L_s(\psi)^2
 =\sup_S\big\{-\widetilde I_\beta(\psi_{RD}\Vert W_S^{-1})\big\}
 =\sup_S\widetilde I_\alpha(\rho_{RA}\Vert W_S).
 \label{eq:jdual}
\end{equation}

Write $W_S=c\omega_R$ with $\Tr\omega_R=1$. Solving for $S$ and imposing $\Tr S=1$ gives
\begin{equation}
 S=c^{-s\beta}\big(\sqrt{\rho_R}\,\omega_R^{-s}\sqrt{\rho_R}\big)^\beta,
 \qquad \logb c=\widetilde D_\beta(\rho_R\Vert\omega_R),
 \label{eq:jnorm}
\end{equation}
where we used $s\beta=\beta-1$. Conversely, \eqref{eq:jnorm} supplies a state $S$ for each admissible $\omega_R$. Scaling $W_R$ by $c$ in \eqref{eq:htgeneral} subtracts $\logb c$ from the value, proving \eqref{eq:jvar}. Choosing $\omega_R=\rho_R$ gives the first inequality in \eqref{eq:jcompare}. The second follows from \eqref{eq:sandwich}.

To see strictness, let $\psi_{RA}$ be pure with nonzero Schmidt probabilities $p_i$. Now $D$ is trivial and $G=\operatorname{diag}(p_i)$ in Schmidt bases. By the Schatten norm H\"older inequality,
\begin{equation}
 \norm G_\beta
 =\norm{Z^{t/2}T_s(\sigma)S^{t/2}}_\beta
 \leq\mnorm{T_s(\sigma)},
\end{equation}
since both outer factors have Schatten $2\beta$-norm one. Taking $S=Z=G^\beta/\Tr G^\beta$ attains equality. Thus $J_\alpha(R;A)_\psi=2H_\beta(A)_\psi$, where $H_u(A)_\psi\defeq(1-u)^{-1}\logb\Tr[\psi_A^u]$ for $u>1$. 
For the singly minimized quantity, the rank-one source reduces \eqref{eq:htstandard} to
\begin{equation}
 2^{-s\widetilde I_\alpha^\downarrow(R;A)_\psi}
   =\max_{\tau_A}\Tr[\psi_A^{1+s}\tau_A^s]
   =\Big(\sum_i p_i^{(1+s)/(1-s)}\Big)^{1-s}.
\end{equation}
H\"older's inequality gives the second equality, attained for $\tau_A$ proportional to $\psi_A^{(1+s)/(1-s)}$. Since $(1+s)/(1-s)=1/(2\alpha-1)$, this recovers the pure-state formula of~\cite[Eq.~(3.45)]{Burri}. If the $p_i$ are not all equal, the R\'enyi entropy decreases strictly with its order. As $1/(2\alpha-1)>\beta>1$, we obtain
\begin{equation}
 \underbrace{2H_{1/(2\alpha-1)}(A)_\psi}_{\widetilde I_\alpha^\downarrow(R;A)_\psi}
 \ <\ \underbrace{2H_{\alpha/(2\alpha-1)}(A)_\psi}_{J_\alpha(R;A)_\psi}
 \ <\ \underbrace{2H(A)_\psi}_{I(R;A)_\psi}
 .\label{eq:purepair}\qedhere
\end{equation}
\end{proof}

For example, take $\ket\psi_{RA}=(2\ket{00}+\ket{11})/\sqrt5$ and $\alpha=2/3$. The three quantities in \eqref{eq:purepair} are $2H_3(A)_\psi$, $2H_2(A)_\psi$, and $2H(A)_\psi$, respectively, or approximately $0.943$, $1.113$, and $1.444$ bits.

Equation~\eqref{eq:jvar} also implies data processing on $A$ when $B$ is trivial. For a channel $\mathcal N$ on $A$, use $\mathcal N(\tau_A)$ in the output optimization in \eqref{eq:htgeneral}. Data processing for $\widetilde D_\alpha$ bounds the first term of \eqref{eq:jvar} from above by its input value, and the penalty is unchanged. The endpoints follow by continuity.

\subsection{State merging when \texorpdfstring{$C$}{C} is trivial}\label{sec:merging}
Set $B=D$ and take $C$ trivial. Alice transfers $A$ to Bob, who holds $D$. We study the quantum communication cost of merging~\cite[Section~3.5]{LWD} with no prescribed final entanglement. Berta et al.~\cite{BCRT} studied the exponent for its net entanglement cost.

\begin{corollary}[Communication cost of state merging]\label{cor:merge}
Let $\psi_{RAD}$ purify $\rho_{RA}$. Alice transfers $A$ to Bob, who holds $D$. Let $F_n^{\rm merge}(M)$ and $F_n^{\rm merge,0}(M)$ denote the optimal merging fidelities with unrestricted preshared entanglement and with none, respectively, as in \eqref{eq:Fn} with trivial $C$. With $\Mt$ as in \eqref{eq:rate} and $F_n^{\rm split}(M)$ and $E_\rho(q)$ as in Corollary~\ref{cor:split}, we have for all positive integers $n,M$,
\begin{equation}
 F_n^{\rm merge}(M)=F_n^{\rm split}(M).
 \label{eq:splitmerge}
\end{equation}
For all $q\geq0$,
\begin{equation}
 \lim_{n\to\infty}-\frac1n\logb F_n^{\rm merge,0}(\Mt)
 =\lim_{n\to\infty}-\frac1n\logb F_n^{\rm merge}(\Mt)=E_\rho(q).
 \label{eq:mergeexp}
\end{equation}
\end{corollary}
\begin{proof}
Conjugating the splitting amplitude in \eqref{eq:ampdef} exchanges $\ket\chi$ and $\ket\zeta$ and gives the merging contractions $V^\dagger$ and $U^\dagger$ after relabeling. This transformation preserves the message dimension and is its own inverse. Thus Lemma~\ref{lem:amp} gives \eqref{eq:splitmerge}, and Corollary~\ref{cor:split} gives the assisted exponent.

It remains to attain the exponent without preshared entanglement. Fix $q$ and $0<\epsilon<1/2$, and choose $s,\sigma$ as in \eqref{eq:balance} for the merging problem. Write $h\defeq H(A)_\sigma$. Since $C$ is trivial, \eqref{eq:delta} gives $\pa=-h$ and the first mixture in \eqref{eq:mixtures} is $\omega_A=\sigma_A$. By \eqref{eq:pairs}, $\widehat T_s(\sigma)$ in \eqref{eq:normalizedT} is an isometry on the span of the $\ket{u_i}$ and sends each $\ket{u_i}$ to $\ket{v_i}$. Thus $\nu_{BA'B'}$ has the same nonzero eigenvalues as $\sigma_A$. The Araki--Lieb inequality and \eqref{eq:marg} give
\begin{equation}
 \pb=H(A'B')_\nu-H(B)_\nu\leq H(BA'B')_\nu=h,
 \qquad \Delta=\pb+h\leq2h .
 \label{eq:mergeentropy}
\end{equation}

Use these weights in Section~\ref{sec:code} at rate $q'\defeq\min\{q,h\}$. Then $M_n(q')2^{n\pa}\leq1$, so \eqref{eq:rankchoice} gives $\Fin=1$ and the message fits in dimension $\Mt$. The bound \eqref{eq:codefidelity} needs \eqref{eq:pairs}--\eqref{eq:marg} but does not require $s$ to be optimal at $q'$. Its exponent is unchanged since \eqref{eq:mergeentropy} implies
\begin{equation}
 [\Delta-2q']_+=[\Delta-2q]_+ .
 \label{eq:mergepenalty}
\end{equation}
Thus \eqref{eq:upper}--\eqref{eq:loss} hold for $F_n^{\rm merge,0}(\Mt)$ with the original $q$. Taking $\epsilon\downarrow0$ gives a limit superior at most $E_\rho(q)$. The reverse bound follows from $F_n^{\rm merge,0}(M)\leq F_n^{\rm merge}(M)$ and \eqref{eq:splitmerge}.
\end{proof}

\paragraph{Decoupling with a fixed reference marginal.}
What happens if Alice discards the message instead of sending it to Bob? Given $\rho_{RA}^{\otimes n}$, Alice appends an independent state $\eta_T$ and applies an isometry $U\colon A^nT\to LQ$. Define
\begin{align}
 \omega_{R^nL}&\defeq\Tr_Q[U(\rho_{RA}^{\otimes n}\otimes\eta_T)U^\dagger],\label{eq:decstate}\\
 F_n^{\rm dec}(M)&\defeq
 \sup_{\eta_T,U,\tau_L:\,|Q|\leq M}
 F(\omega_{R^nL},\rho_R^{\otimes n}\otimes\tau_L).
 \label{eq:decfid}
\end{align}
This is catalytic decoupling~\cite[Definition~2]{LYrel}. The isometry can be extended to a unitary by appending a pure ancilla and enlarging $L$ without changing $|Q|$. For standard decoupling, denoted by $F_n^{\rm dec,0}(M)$, take $T$ trivial. Li and Yao~\cite[Eq.~(51)]{LYsc} allowed the reference state in the product to vary. They asked in~\cite[Section~VII]{LYsc} for the exponent when it is fixed to $\rho_R^{\otimes n}$ as in \eqref{eq:decfid}.

\begin{corollary}[Decoupling]\label{cor:dec}
For every state $\rho_{RA}$, standard and catalytic decoupling with fixed reference marginal in \eqref{eq:decstate}--\eqref{eq:decfid} have the same strong converse exponent at every discard rate $q\geq0$. With $\Mt$ and $E_\rho(q)$ defined in \eqref{eq:rate} and \eqref{eq:splitexp}, respectively,
\begin{equation}
 \lim_{n\to\infty}-\frac1n\logb F_n^{\rm dec,0}(\Mt)
 =\lim_{n\to\infty}-\frac1n\logb F_n^{\rm dec}(\Mt)=E_\rho(q).
 \label{eq:decexp}
\end{equation}
\end{corollary}
\begin{proof}
We recall the equivalence of merging and decoupling~\cite[Proposition~11]{LYrel} to track the role of the catalyst. Purify $\eta_T$ on $TT_B$. After Alice applies $U$, the systems $D^nT_BQ$ purify $\omega_{R^nL}$. A purification of the product in \eqref{eq:decfid} is $\ket\psi_{RA'D'}^{\otimes n}\otimes\ket\zeta_{LL_B}$, where $\ket\zeta$ purifies $\tau_L$. Enlarge $L_B$ as needed. By Uhlmann's theorem~\cite{Uhlmann}, the fidelity is the maximum squared overlap over isometries from $D^nT_BQ$ to $(A'D')^nL_B$. These are precisely Bob's decoding isometries when he receives $Q$. Optimizing over $\tau_L$ allows every testing vector in \eqref{eq:maxzeta}. We obtain
\begin{equation}
 F_n^{\rm dec}(M)=F_n^{\rm merge}(M),\qquad
 F_n^{\rm dec,0}(M)=F_n^{\rm merge,0}(M),
 \label{eq:decmerge}
\end{equation}
since taking $T$ trivial also removes the shared state. Equation~\eqref{eq:mergeexp} now gives \eqref{eq:decexp}.
\end{proof}

The same exponent holds under the asymptotic rate constraint of Li and Yao~\cite[Eq.~(53)]{LYsc}. Any sequence of discard rates with limit superior at most $q$ eventually obeys the bound $q+\delta$ for every $\delta>0$. Monotonicity of the optimal fidelity in the discard dimension and continuity of $E_\rho$ in \eqref{eq:splitexp} give the converse as $\delta\downarrow0$. For the reverse bound, at each fixed budget in \eqref{eq:decexp} choose a protocol with fidelity at least half the supremum. The factor of two contributes only $1/n$ to the normalized negative logarithm.

By Li and Yao~\cite[Proposition~6]{LYrel}, catalytic decoupling with the same fixed marginal also has exponent $E_\rho(q)$ when Alice performs a projective measurement with at most $2^{2nq}$ outcomes and forgets the outcome, or applies a uniform mixture of at most $2^{2nq}$ unitaries. To see why rounding does not affect the exponent, consider $m$ unitaries. Set $d=\lceil\sqrt m\rceil$ and append a uniform mixture of $m$ orthogonal maximally entangled states of local dimension $d$. Apply the corresponding controlled unitary, extending it by the identity on the unused subspace. Discarding one half leaves the desired mixture of outputs tensored with $I/d$. A projective measurement with $m$ outcomes and the outcome forgotten is obtained by averaging the $m$ powers of the unitary assigning distinct $m$th roots of unity to its projectors. Conversely, the simulation in~\cite[Proposition~6]{LYrel} of discarding a $d$-dimensional system uses $d^2$ outcomes or unitaries. Since $0\leq\logb\lceil\sqrt m\rceil-\tfrac12\logb m\leq1$, the rounding changes the rate by at most $1/n$.

\subsection{Blind quantum data compression when \texorpdfstring{$BC$}{BC} is trivial}\label{sec:compression}
When both side information systems are trivial, $\psi_{RA}$ is pure. Alice compresses $A^n$ into $Q$, and Bob decompresses $Q$ into $(A')^n$. The fidelity in \eqref{eq:Fn} tests the joint state with $R^n$, so the figure of merit is the entanglement fidelity of the source $\psi_A^{\otimes n}$.

\begin{corollary}[Blind quantum data compression]\label{cor:compression}
Let $\psi_{RA}$ purify the source $\psi_A$ and let $H_u(A)_\psi\defeq(1-u)^{-1}\logb\Tr[\psi_A^u]$ for $u>1$. For $q\geq0$, the strong converse exponent in \eqref{eq:exdef} for blind quantum data compression, with or without preshared entanglement, is
\begin{equation}
 E_\psi(q)=\sup_{u>1}\frac{2(u-1)}{u}\big[H_u(A)_\psi-q\big].
 \label{eq:compressionexp}
\end{equation}
\end{corollary}
\begin{proof}
With $B$ and $C$ trivial, Corollary~\ref{cor:merge} applies to both resource settings. The pure-state calculation in Proposition~\ref{prop:j} gives $J_\alpha(R;A)_\psi=2H_u(A)_\psi$ for $u=\alpha/(2\alpha-1)$, including when the nonzero Schmidt probabilities are all equal. Substituting into \eqref{eq:splitexp} and using $(1-\alpha)/\alpha=(u-1)/u$ gives \eqref{eq:compressionexp}.
\end{proof}
This recovers the unassisted exponent of Berta and Yao~\cite[Theorem~15]{BY} and shows that even unlimited preshared entanglement leaves it unchanged.

\subsection{One-way classical communication}\label{sec:classical}
We return to an arbitrary pure source $\psi_{RABC}$. How does the exponent change if Alice can send only classical information? Teleportation and superdense coding allow us to answer this question directly.

\begin{corollary}[Classical communication cost of state redistribution]\label{cor:classical}
Let $\psi_{RABC}$ be pure and let $F_n^{\rm cl}(N)$ be the optimal fidelity in \eqref{eq:Fn} when Alice sends a single classical message with at most $N$ values and preshared entanglement is unrestricted. With $\Ex$ and $\CMI{\alpha}$ as in \eqref{eq:exdef} and \eqref{eq:renyi}, the strong converse exponent at $r\geq0$ bits per copy is
\begin{equation}
 \lim_{n\to\infty}-\frac1n\logb F_n^{\rm cl}(\lfloor 2^{nr}\rfloor)
 =\Ex(r/2)=\sup_{1/2<\alpha<1}\frac{1-\alpha}{\alpha}
 \big[\CMI{\alpha}-r\big].
 \label{eq:classicalexp}
\end{equation}
\end{corollary}
\begin{proof}
Teleportation of an $M$-dimensional system and superdense coding of $M^2$ classical messages~\cite{Werner} give the two directions of
\begin{equation}
 F_n^{\rm cl}(M^2)=F_n(M).
 \label{eq:classicalfinite}
\end{equation}
Set $N=\lfloor 2^{nr}\rfloor$. By monotonicity,
\begin{equation}
 F_n(\lfloor\sqrt N\rfloor)\leq F_n^{\rm cl}(N)\leq F_n(\lceil\sqrt N\rceil).
 \label{eq:classicalsqueeze}
\end{equation}
The lower message dimension is $M_n(r/2)$ and the upper one is at most $2^{nr/2}+1$. Apply \eqref{eq:exponent} on the left and \eqref{eq:one} on the right, using $\logb\lceil\sqrt N\rceil\leq nr/2+1$. Taking the supremum over $s$ in the converse gives \eqref{eq:classicalexp}.
\end{proof}

In particular, splitting and merging with free entanglement both have exponent $E_\rho(r/2)$ at $r$ bits per copy. The respective thresholds for classical and quantum communication are $I(R;A)_\rho$ bits and $\tfrac12 I(R;A)_\rho$ qubits per copy.

\clearpage
\section{Properties and computation of \texorpdfstring{$I_\alpha(R;A|B)$ and $\Ex(q)$}{the information and the exponent}}\label{sec:properties}
Given a state on $RAB$, how can we compute its R\'enyi conditional mutual information? Which properties of conditional mutual information carry over to this family? We first give a semidefinite program for a fixed order. Its constraints give a direct proof of data processing on $R$ and help explain why $A$ behaves differently. We then consider the exponent and the running time for both computations.

\subsection{A semidefinite program at a fixed order}\label{sec:fixed}
Let $\psi_{RABC}$ purify $\psi_{RAB}$. We define $I_{1/2}$ and $I_1$ by the limits in \eqref{eq:introlimits}. At order one, we simply evaluate the four entropies in \eqref{eq:threshold}. For $1/2\leq\alpha<1$, set $s=(1-\alpha)/\alpha$. Our starting point is the weighted matrix $T_s(\sigma)$ in \eqref{eq:T}. We can move its inverse powers to the diagonal blocks of a positive semidefinite matrix. In this way, the only off-diagonal blocks involve the known matrix $G$ in \eqref{eq:Gintro} and its adjoint.

For the four states in \eqref{eq:tuple}, allowing also singular states, the optimal value $t_s$ is defined as
\begin{equation}
 t_s\defeq\max_{\sigma,\,t\in\mathbb R}
 \left\{t:\begin{pmatrix}
  \sy^{s}\otimes\sz^{1-s}&tG\\
  tG^\dagger&\sx^{1-s}\otimes\se^s
 \end{pmatrix}\geq0\right\}.
 \label{eq:psd}
\end{equation}
To see the connection to \eqref{eq:T}, first suppose that the four states are positive definite. Multiply the block matrix in \eqref{eq:psd} on both sides by the direct sum of the inverse square roots of its diagonal blocks. The resulting condition is
\begin{equation}
 \begin{pmatrix}I&tT_s(\sigma)\\ tT_s(\sigma)^\dagger&I\end{pmatrix}\geq0
 \quad\Longleftrightarrow\quad |t|\mnorm{T_s(\sigma)}\leq1,
 \label{eq:congruence}
\end{equation}
where the equivalence follows by taking the Schur complement of the upper left block. Thus, maximizing over $t$ and then over $\sigma$ gives
\begin{equation}
 t_s=\max_{\sigma>0}\frac{1}{\mnorm{T_s(\sigma)}}=\frac{1}{L_s(\psi)}.
 \label{eq:recip}
\end{equation}
Indeed, allowing singular states cannot increase this value. Given any feasible tuple, mix each state with the maximally mixed state with probability $\eta\in(0,1)$. By operator monotonicity of the powers on the separate factors, each new diagonal block dominates $1-\eta$ times the original block. Thus $(1-\eta)t$ is feasible with positive definite states, and we can take $\eta$ arbitrarily small. It follows from \eqref{eq:c} and \eqref{eq:renyi} that
\begin{equation}
 \CMI{\alpha}=\frac{2}{s}\logb t_s,\qquad c_\psi(s)=2\logb t_s .
 \label{eq:psdvalue}
\end{equation}

\paragraph{How to implement the powers.}
Each diagonal block of \eqref{eq:psd} has the form $D_s\defeq D_0^{1-s}D_1^s$ for commuting positive semidefinite operators $D_0,D_1$. For the upper block, take $D_0=I_B\otimes\sz$ and $D_1=\sy\otimes I_{A'B'}$. For rational $s$ we implement these powers by linear matrix inequalities. See~\cite[Theorem~3]{FS} for general matrix geometric means.

We begin with a square root. For commuting positive semidefinite operators $L,H$, consider the constraints
\begin{equation}
 Z\geq0,\qquad\begin{pmatrix}L&Z\\ Z&H\end{pmatrix}\geq0 .
 \label{eq:halfblock}
\end{equation}
The largest feasible $Z$ is $(LH)^{1/2}$. For $L>0$, the Schur complement gives $(L^{-1/2}ZL^{-1/2})^2\leq L^{-1/2}HL^{-1/2}$. Take square roots and use commutativity. Equality is attainable. Adding a multiple of the identity and taking a limit handles singular operators.

For example, $\alpha=3/4$ gives $s=1/3$. To obtain $D_{1/3}$, impose
\begin{equation}
 Y,Z\geq0,\qquad
 \begin{pmatrix}D_1&Z\\ Z&Y\end{pmatrix}\geq0,\qquad
 \begin{pmatrix}D_0&Y\\ Y&Z\end{pmatrix}\geq0 .
 \label{eq:treeexample}
\end{equation}
The largest possible $Y$ is $D_{1/3}$. Figure~\ref{fig:means} illustrates why the same variable $Y$ occurs in both constraints. Starting from four leaves, we take geometric means twice. At equality, the three leaves $D_0,D_0,D_1$ and the fourth leaf $Y$ give the root $(D_0^2D_1Y)^{1/4}=Y$ for $Y=D_0^{2/3}D_1^{1/3}$. To prove optimality, we also need to bound every feasible $Y$, including those that need not commute with $D_0$ and $D_1$. We do so next for all rational orders.

\begin{figure}[p]
\centering
\includegraphics[width=160mm]{figures/means.pdf}
\caption{Implementing the order $\alpha=3/4$, for which $s=1/3$. In \eqref{eq:leaves}, the first two leaves coincide, so we replace their parent by $D_0$. The two remaining internal nodes give the constraints in \eqref{eq:treeexample}. The dashed line identifies the fourth leaf with the root. Repeated use of \eqref{eq:treebound} proves that no feasible root exceeds $D_0^{2/3}D_1^{1/3}$.}
\label{fig:means}
\end{figure}

In general, write $s=p/m$ with $0<p<m$ and let $N=2^k$ be the least power of two at least $m$. Take a binary tree with $N$ leaves, all at depth $k$. Its root variable is $Y$. Label the leaves in order by
\begin{equation}
 \underbrace{D_0,\ldots,D_0}_{m-p},\quad
 \underbrace{D_1,\ldots,D_1}_{p},\quad
 \underbrace{Y,\ldots,Y}_{N-m}.
 \label{eq:leaves}
\end{equation}
Replace each subtree with identical labels by its label. For every remaining internal node $Z$, including the root, impose \eqref{eq:halfblock} with its children as $L,H$. At each level, construct only the intervals crossing a boundary at $m-p$ or $m$ in \eqref{eq:leaves}. Integer division locates these at most two nodes without listing the leaves.

Why is $D_s$ the largest feasible root? Take $Y\leq W$ with $W$ commuting with $D_0,D_1$, e.g., $W=aI$ for large $a$. Replace each leaf labeled $Y$ by $W$. Moving up the tree, replace each child by its commuting upper bound. This only increases diagonal blocks, so \eqref{eq:halfblock} gives
\begin{equation}
 Y\leq(D_0^{m-p}D_1^p W^{N-m})^{1/N}=D_s^{1-\beta} W^\beta,\qquad
 \beta\defeq1-m/N .
 \label{eq:treebound}
\end{equation}
If $N=m$, this is $Y\leq D_s$. Otherwise, using the new bound in place of $W$ repeatedly gives $Y\leq a^{\beta^j}D_s^{1-\beta^j}$ after $j$ steps. Thus $Y\leq D_s$. Conversely, take $Y=D_s$ and all internal geometric means to attain equality. We use a separate tree for each diagonal block in \eqref{eq:psd} and substitute the two roots in place of these blocks. Increasing either root to its largest feasible value preserves positivity. We thus obtain an exact semidefinite program. At $s=1$ we use $D_1$ directly for each block.

We can use the full spaces in place of \eqref{eq:spaces}. In support-adapted coordinates, extend states and node variables by zero. Using the full identity operators at the leaves only increases the diagonal blocks. Conversely, compress all constraints to the supports and restore each state's trace by adding a multiple of the support identity. This too only increases diagonal blocks. Hence the value is unchanged.

Algorithm~\ref{alg:order} gives the construction explicitly. Each call to \textsc{Root} uses its own stored values and adds its constraints to a single semidefinite program. We number the leaves starting at zero, so that a node of width $w$ represents the half-open interval $[a,a+w)$ of leaf indices. We need only store nodes whose intervals contain a change of label in their interior. For example, Figure~\ref{fig:means} requires one such node at each of two levels. Appendix~\ref{sec:computation} explains how to set the numerical precision and optimize over the order.

\begin{algorithm}[p]
\caption{Computing $\CMI{\alpha}$ for a rational order $\alpha\in[1/2,1]$}\label{alg:order}
\small
\smallskip
\setlength{\parindent}{0pt}
\newcommand{\astep}[2]{\par\vspace{2pt}\noindent\hangindent=#1\relax\hspace*{#1}#2\par}
\textbf{Input.} The marginal $\psi_{ABC}$ or $\psi_{RAB}$, and the order $\alpha$. If needed, obtain the other marginal by purifying the input as in Appendix~\ref{sec:computation}.

\medskip
\textbf{Procedure} \textsc{Root}$(D_0,D_1,p,m)$
\astep{1em}{\textbf{If} $p=m$, \textbf{return} $D_1$.}
\astep{1em}{Set $N\gets 2^{\lceil\logb m\rceil}$. Introduce a positive semidefinite variable $Y$.}
\astep{1em}{Use the labels $D_0,D_1,Y$ on $[0,m-p)$, $[m-p,m)$, $[m,N)$, respectively.}
\astep{1em}{\textbf{For} $w=2,4,\ldots,N$ in successive powers of two \textbf{do}}
\astep{2em}{Set $\mathcal A\gets\{w\lfloor b/w\rfloor:\ b\in\{m-p,m\},\ b\bmod w\ne0\}$.}
\astep{2em}{\textbf{For each} $a\in\mathcal A$ \textbf{do}}
\astep{3em}{Let $L,H$ be the values of the left and right halves of $[a,a+w)$. For either half, use its stored value if present and its first leaf's label otherwise.}
\astep{3em}{If $w=N$, set $Z\gets Y$. Otherwise, introduce a new variable $Z\geq0$.}
\astep{3em}{Impose $\left(\begin{smallmatrix}L&Z\\ Z&H\end{smallmatrix}\right)\geq0$ and store $Z$ as the value of $[a,a+w)$.}
\astep{1em}{\textbf{Return} $Y$.}

\medskip
\textbf{Main procedure}
\astep{1em}{\textbf{If} $\alpha=1$, \textbf{return} $I(R;A|B)_\psi$ from \eqref{eq:threshold}.}
\astep{1em}{Form $G$ by \eqref{eq:Gintro}. Write $s=(1-\alpha)/\alpha=p/m$ in lowest terms.}
\astep{1em}{Introduce four positive semidefinite, trace-one variables on the full spaces in \eqref{eq:tuple} and a real variable $t$.}
\astep{1em}{$Y_{\rm row}\gets\textsc{Root}(I_B\otimes\sz,\,\sy\otimes I_{A'B'},\,p,m)$.}
\astep{1em}{$Y_{\rm col}\gets\textsc{Root}(\sx\otimes I_{C'},\,I_{AC}\otimes\se,\,p,m)$.}
\astep{1em}{Impose $\left(\begin{smallmatrix}Y_{\rm row}&tG\\ tG^\dagger&Y_{\rm col}\end{smallmatrix}\right)\geq0$. Maximize $t$ subject to all constraints, obtaining $t_s$.}
\astep{1em}{\textbf{Return} $(2/s)\logb t_s$.}
\smallskip
\end{algorithm}

\clearpage
\subsection{Information inequalities and their operational consequences}\label{sec:structural}
We now use the semidefinite program in \eqref{eq:psd} to prove duality and data processing on the reference. We then relate the derivative with respect to the order to the entropy difference in \eqref{eq:delta} and derive bounds on the exponent.

\begin{proposition}\label{prop:structure}
Let $\psi_{RABC}$ be pure and $1/2\leq\alpha\leq1$, with $\CMI{\alpha}$ defined by \eqref{eq:renyi} and \eqref{eq:introlimits}. This quantity is additive on independent states, continuous and nondecreasing in $\alpha$, and satisfies
\begin{equation}
 0\leq-\logb\Rec(A;R|B)_\psi\leq\CMI{\alpha}\leq I(R;A|B)_\psi
 \leq2\logb\min\{|R|,|A|\} .
 \label{eq:ibounds}
\end{equation}
It vanishes exactly when $\psi_{RAB}$ is a quantum Markov chain $R$--$B$--$A$, i.e., a channel on $B$ recovers $A$ perfectly as in \eqref{eq:rec}. The function $\alpha\mapsto(1-\alpha)\CMI{\alpha}$ is concave. For every channel $\mathcal N\colon R\to R_0$ and $\varphi_{R_0AB}\defeq(\mathcal N\otimes\operatorname{id}_{AB})(\psi_{RAB})$,
\begin{equation}
 I_\alpha(R;A|C)_\psi=\CMI{\alpha}\geq I_\alpha(R_0;A|B)_\varphi .
 \label{eq:idpi}
\end{equation}
\end{proposition}
\begin{proof}
Theorem~\ref{thm:limits} gives additivity, order monotonicity, and the middle bounds in \eqref{eq:ibounds}. For the dimension bound use $I(R;A|B)=H(A|B)-H(A|RB)$ and then exchange $R,A$. If $\CMI{\alpha}=0$, \eqref{eq:ibounds} gives perfect recovery. Conversely, perfect recovery implies $I(R;AB)_\psi\leq I(R;B)_\psi$ by data processing, so $I(R;A|B)_\psi=0$. Continuity follows from concavity of $c_\psi$ in the interior and \eqref{eq:introlimits}. Moreover, $(1-\alpha)\CMI{\alpha}=\alpha c_\psi((1-\alpha)/\alpha)$ is concave. Indeed, for a mixture $\alpha=\sum_i p_i\alpha_i$, the corresponding $s$ is the mixture of the $s_i$ with probabilities $p_i\alpha_i/\alpha$.

Local isometries on any system preserve the value by the support convention in Section~\ref{sec:bases}. For duality, exchange $B$ and $C$ in \eqref{eq:Gintro}. The new matrix is $G^\dagger$ up to permutations, since its entry at row $(c,a'c')$ and column $(a,b,b')$ is $\overline{G_{b'a b,\,a'c'c}}$. Interchanging the two diagonal blocks in \eqref{eq:psd} and permuting the weights proves equality.

For data processing, use the full spaces of Section~\ref{sec:fixed} and a rational $1/2<\alpha<1$. Implement $\mathcal N$ by an isometry $R\to R_0D$, and let $\varphi_{R_0ABCD}$ be the resulting pure state. Tracing out $D$ from $\varphi_{ABCD}$ gives $\psi_{ABC}$. In terms of \eqref{eq:Gintro}, this means
\begin{equation}
 G_\psi=G_\varphi J,\qquad
 J\ket\xi_{ACC'}\defeq\ket\xi_{ACC'}\otimes\sum_d\ket{d,d}_{DD'},
 \label{eq:compress}
\end{equation}
where we order the factors as $ACD,C'D'$ and use an unnormalized vector. In the program for $\varphi$, replace the main block matrix $K$ by $(I\oplus J)^\dagger K(I\oplus J)$. Its lower diagonal block becomes $J^\dagger YJ$ for the column tree. Replace every node $Z$ of this tree by $J^\dagger ZJ$. Each constraint \eqref{eq:halfblock} stays positive by the same congruence on both children. At the leaves,
\begin{equation}
\begin{aligned}
 J^\dagger(\sigma_{ACD}\otimes I_{C'D'})J&=(\Tr_D\sigma_{ACD})\otimes I_{C'},\\
 J^\dagger(I_{ACD}\otimes\sigma_{C'D'})J&=I_{AC}\otimes(\Tr_{D'}\sigma_{C'D'}).
\end{aligned}
 \label{eq:leavestrace}
\end{equation}
These are precisely the required operators for $\psi$. Hence every feasible $t$ for $\varphi$ is feasible for $\psi$. Equation~\eqref{eq:psdvalue} gives \eqref{eq:idpi} at rational orders below one, and continuity gives all remaining orders.
\end{proof}

\paragraph{Differentiating with respect to the order.}
For $0<s<1$, choose any minimizing tuple in \eqref{eq:L} and fix $X_S=\sigma_S^{\theta_S(s)}$. By \eqref{eq:phi}, \eqref{eq:jointmin}, and \eqref{eq:line}, for $0<r<1$,
\begin{equation}
 -2\Phi(r,X)\leq c_\psi(r)\leq c_\psi(s)+(r-s)\Delta .
 \label{eq:derivative}
\end{equation}
The bounds agree at $r=s$ and have the same derivative there by \eqref{eq:Hder}. Thus $c_\psi'(s)=\Delta$ in \eqref{eq:delta} for every optimizer. By \eqref{eq:renyi}, $\alpha(1-\alpha)\,\dd\CMI{\alpha}/\dd\alpha=\CMI{\alpha}-\Delta$.

\paragraph{Consequences for the exponent.}
For $q\geq0$ the exponent $\Ex(q)$ in \eqref{eq:exdef} inherits duality and data processing on $R$ from \eqref{eq:idpi} by taking the supremum in \eqref{eq:alphaexp}. It is convex, nonincreasing, and $2$-Lipschitz in the rate because the slopes in \eqref{eq:exponent} lie in $[-2,0]$. By \eqref{eq:ibounds} and the endpoint terms,
\begin{equation}
 [-\logb\Rec(A;R|B)_\psi-2q]_+\leq\Ex(q)
 \leq[I(R;A|B)_\psi-2q]_+,\qquad [x]_+\defeq\max\{x,0\}.
 \label{eq:ratebounds}
\end{equation}
For $2q<I(R;A|B)_\psi$, an order sufficiently close to one gives a positive term. Thus the exponent vanishes exactly at and above the threshold in \eqref{eq:threshold}.

\begin{remark}[Examples]\label{rem:examples}
When $\psi_{AC},\psi_{AB},\psi_B,\psi_C$ have flat nonzero spectra, every order gives $I(R;A|B)_\psi$ and $\Ex(q)=[I(R;A|B)_\psi-2q]_+$. For pure qubit stabilizer states, binary Gaussian elimination on the stabilizer generators therefore suffices to compute both quantities.

Conditioning matters for data processing on $A$. Proposition~\ref{prop:j} implies that a channel on $A$ cannot increase $J_\alpha(R;A)_\rho$. With nontrivial $B$, erasing part of $A$ can increase both $\CMI{\alpha}$ and $\Ex(q)$ even for a classical marginal on $RAB$. Appendix~\ref{app:examples} proves the flat-spectrum formula and gives an example in which the maximizing order lies in the interior even at $q=0$.
\end{remark}

\begin{remark}[Efficient approximation]\label{rem:computation}
For an explicitly given rational marginal $\psi_{RAB}$ or $\psi_{ABC}$, rational $\alpha\in[1/2,1]$, and rational $q\geq0$, we can approximate both $\CMI{\alpha}$ and $\Ex(q)$ to additive error $\varepsilon$ in time polynomial in the input length and $\logb(1/\varepsilon)$. Algorithm~\ref{alg:order} evaluates a fixed rational order using \eqref{eq:psd} below order one and the entropies in \eqref{eq:threshold} at order one. Concavity of $c_\psi(s)-2sq$ then permits a one-dimensional search for the exponent. Appendix~\ref{sec:computation} gives the precision and running-time bounds. The size of the explicit matrix can grow exponentially with the number of qubits.
\end{remark}

\section{Conclusion}
The weighted operator norm of $G$ in \eqref{eq:Gintro} bounds the fidelity of state redistribution, and the corresponding singular vectors specify a protocol attaining the exponent in \eqref{eq:alphaexp}. As the example in Appendix~\ref{app:erasure} shows, an interior order can be necessary even when Alice sends no qubits.

The additive quantity $\CMI{\alpha}$ is nondecreasing in the order and vanishes exactly for quantum Markov chains. For trivial $B$, it obeys data processing on $A$ and can lie strictly between the singly minimized sandwiched R\'enyi mutual information and the ordinary mutual information (Proposition~\ref{prop:j}). With nontrivial $B$, a channel on $A$ can increase both $\CMI{\alpha}$ and $\Ex(q)$.

Theorem~\ref{thm:compute} gives polynomial-time approximations for explicit rational input, whose size can grow exponentially with the number of sites in a lattice. For pure qubit stabilizer states, the stabilizer generators suffice (Corollary~\ref{cor:flat}). Can one also exploit symmetries or tensor networks to evaluate $\CMI{\alpha}$ for large regions?

When $C$ is trivial, preshared entanglement leaves the merging exponent unchanged (Corollary~\ref{cor:merge}). Corollary~\ref{cor:dec} answers the question of Li and Yao~\cite[Section~VII]{LYsc} for a fixed reference marginal and shows that a catalyst leaves the exponent unchanged. For general $C$, a constraint on the initial Schmidt rank can prevent us from balancing the two bounds in \eqref{eq:rankmax}. What is the trade-off between the communication and entanglement rates for a fixed decay exponent?

Can quantum feedback lower the strong converse exponent when only forward communication is charged? Berta, Christandl, and Touchette~\cite[Theorem~6]{BCT} proved a strong converse for forward communication in the presence of feedback. Leditzky, Wilde, and Datta~\cite[Theorem~3.4]{LWD} derived explicit R\'enyi bounds for interactive protocols. Extending \eqref{eq:physical} to this setting would require accounting for correlations of the returning messages with earlier forward messages.

Two other operational interpretations of conditional mutual information arise in the conditional quantum one-time pad~\cite{SWW} and state deconstruction~\cite{BBMWletter,BBMW}. For the conditional quantum one-time pad, how should we combine the decoding and secrecy criteria to formulate a strong converse exponent? For state deconstruction, how should we account jointly for disturbance and local recoverability? Can we determine the resulting exponents, and does the R\'enyi conditional mutual information in \eqref{eq:renyi} characterize either of them?

Finally, how does $\Ex(q)$ approach zero as $q$ increases to $I(R;A|B)_\psi/2$? By \eqref{eq:alphaexp}, the left derivative of $\CMI{\alpha}$ at $\alpha=1$ could identify the information variance governing the leading correction near this threshold.

\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
Mark M. Wilde thanks Amir Arqand and Roberto Rubboli for helpful conversations during their joint work on log-Euclidean R\'enyi conditional mutual information~\cite{RAW}. He also acknowledges support from the School of Electrical and Computer Engineering at Cornell University.

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT contributed substantially to this research. In response to questions and suggestions from the authors, ChatGPT developed the proofs of the strong converse exponent in Theorem~\ref{thm:main} and the properties of the R\'enyi conditional mutual information in Theorem~\ref{thm:limits}. ChatGPT also developed the comparison with sandwiched R\'enyi mutual information and the corollaries in Section~\ref{sec:corollaries}, the example in Appendix~\ref{app:examples}, and the algorithm in Appendix~\ref{sec:computation}. The authors proposed approaches, questioned individual steps, and sought simpler proofs. ChatGPT also helped search the literature, prepare the figures, draft and revise the manuscript, and conduct several rounds of internal mathematical and editorial review. The authors take responsibility for the contents of this paper.
\clearpage
\appendix
\begingroup
\small
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\section{Flat spectra and a counterexample to data processing}\label{app:examples}
\subsection{Flat spectra and stabilizer states}\label{sec:examples}
The order dependence disappears for a class of states of interest in many-body physics. A state has a flat spectrum if all its nonzero eigenvalues are equal.

\begin{corollary}\label{cor:flat}
Let $\psi_{RABC}$ be pure, and suppose that $\psi_{AC},\psi_{AB},\psi_B,\psi_C$ have flat spectra. Then the exponent in \eqref{eq:exdef} and the information measures in \eqref{eq:threshold}, \eqref{eq:rec}, and \eqref{eq:renyi} satisfy, for $q\geq0$ and $1/2\leq\alpha\leq1$,
\begin{align}
 \CMI{\alpha}&=I(R;A|B)_\psi=-\logb\Rec(A;R|B)_\psi,\label{eq:flatI}\\
 \Ex(q)&=[I(R;A|B)_\psi-2q]_+ .\label{eq:flatE}
\end{align}
\end{corollary}
\begin{proof}
Let $r_S$ be the rank of $\psi_S$. We can factor the matrix in \eqref{eq:Gintro} by leaving the reference index open. In the full product bases, the two factors are defined by $X_{br,ac}\defeq\psi_{rabc}$ and $Y_{a'b',rc'}\defeq\overline{\psi_{ra'b'c'}}$. Thus
\begin{equation}
 G=(I_B\otimes Y)(X\otimes I_{C'}),\qquad
 X^\dagger X=\psi_{AC}^{\T},\qquad YY^\dagger=\psi_{A'B'}^{\T}.
 \label{eq:factorG}
\end{equation}
It follows that $\mnorm G^2\leq1/(r_{AC}r_{AB})$. At $s=1$, take the maximally mixed weights on the supports of $B$ and $C'$ in \eqref{eq:T}. The recovery identity after \eqref{eq:uhlmann} gives
\begin{equation}
 \Rec(A;R|B)_\psi=L_1(\psi)^2\leq r_Br_C\mnorm G^2
 \leq\frac{r_Br_C}{r_{AC}r_{AB}}=2^{-I(R;A|B)_\psi}.
 \label{eq:flatrecovery}
\end{equation}
The last equality follows from purity and $H(S)_\psi=\logb r_S$ for the four marginals. Equations~\eqref{eq:sandwich} and \eqref{eq:ratebounds} now give the claims.
\end{proof}

For a pure stabilizer state with the qubits partitioned among $R,A,B,C$, every marginal is proportional to a projector. Indeed, tracing out the complement of $S$ leaves precisely the stabilizers supported in $S$~\cite[Eqs.~(5)--(6)]{FCYBC}. If $g_S$ of these are independent and generate this subgroup, its common $+1$ eigenspace has dimension $2^{n_S-g_S}$ for $n_S$ qubits in $S$. Thus $H(S)_\psi=n_S-g_S$. Represent each of the $n$ independent Pauli generators by a binary row with two bits per qubit. Then $g_S$ is the nullity of the map from generator coefficients to the Pauli label outside $S$. Gaussian elimination gives the four entropies in $O(n^3)$ binary operations. Equations~\eqref{eq:flatI}--\eqref{eq:flatE} thus give both quantities exactly in time polynomial in $n$ and the bit length of a rational $q$. For a product of Bell pairs, each pair joining $R$ to $A$ contributes two bits to $I(R;A|B)_\psi$ and all other pairs contribute zero.

\subsection{Erasing part of the transferred share}\label{app:erasure}
For nontrivial $B$, a channel on $A$ can increase both $I_\alpha$ and the exponent. In the following example, Alice and Bob exploit two values of a shared label to obtain a large overlap without communicating. Erasing a letter from $A$ removes this possibility even though $\psi_{RAB}$ is classical. Write $\Ex(q;R;A|B)_\psi$ for the exponent.

Let $x=(x_1,x_2)$ be two independent uniform letters from an alphabet of size $d=125$. Let $j\in\{0,1\}$ be independent of $x$, with $(p_0,p_1)=(1/5,4/5)$. Write $x_{\leq j}$ for the first $j$ letters, including the empty string. The source is defined as
\begin{equation}
 \ket\psi_{RABC}\defeq
 \sum_{x,j}\frac{\sqrt{p_j}}{d}\ket x_R\ket{j,x_{j+1}}_A
                    \ket{j,x_{\leq j}}_B\ket{x,j}_C .
 \label{eq:twoflags}
\end{equation}
Without communication, the parties can map the input terms with $j=1$ to the target terms with $j=0$. Alice maps $\ket{1,x_2}_A\ket{x,1}_C$ to $\ket{x,0}_{C'}$ locally, and Bob maps $\ket{1,x_1}_B$ to $\ket{0,x_1}_{A'}\ket{0,\emptyset}_{B'}$ locally. Extend both maps by zero to obtain contractions. The resulting overlap is $\sqrt{p_0p_1}=2/5$. Repeating these maps in \eqref{eq:optamp} gives
\begin{equation}
 c_\psi(s)\leq\Ex(0;R;A|B)_\psi\leq-2\logb(2/5)\qquad(0<s<1).
 \label{eq:beforeerase}
\end{equation}

Now erase the letter when $j=0$, retaining the label. For a blank symbol $\bot$ the channel is implemented by the isometry $A\to\widehat A D$ specified by
\begin{equation}
 \ket{0,u}\mapsto\ket{0,\bot}\ket u_D,\qquad
 \ket{1,u}\mapsto\ket{1,u}\ket\bot_D .
 \label{eq:erasechannel}
\end{equation}
Alice retains $CD$ in the new pure state $\widehat\psi$. Bob's input still specifies $j$ letters. His target with label $k$ specifies $2k$ letters. For the input and target, respectively, his basis labels are thus $y=(j,x_{\leq j})$ and $z=(k,x_{\leq 2k})$. Alice's corresponding basis labels are $(x,j)$ and $(x,k)$ because $D$ is determined by her record in $C$. By \eqref{eq:Gintro}, the only nonzero entries are
\begin{equation}
 G_{yz,\,(x,j)(x,k)}=\sqrt{p_jp_k}/d^2
 \quad\text{for consistent labels}.
 \label{eq:flagrows}
\end{equation}
A row is compatible if the prefixes in $y$ and $z$ agree on their common part. Each column has at most one nonzero entry. In \eqref{eq:T} take $s=2/3$ and use diagonal weights with label probabilities $(w_0,w_1)=(5/9,4/9)$, uniform within each label. The four weights on Alice's input and output and Bob's input and output, respectively, are $w_j/d^2,w_k/d^2,w_j/d^j,w_k/d^{2k}$.

The choice $p_0/w_0=d^{-1/3}p_1/w_1=9/25$ balances the three largest squared row norms below. A compatible row contains $d^{2-\max\{j,2k\}}$ nonzero entries. Multiplying this count by the magnitude squared of a weighted entry gives the squared row norm
\begin{equation}
 \frac{p_jp_k}{w_jw_k}\,d^{-\max\{j,2k\}+sj+(1-s)2k}
 =\left(\frac9{25}\right)^2
 \begin{pmatrix}1&1/125\\ 1&1\end{pmatrix}_{j,k}.
 \label{eq:flagvalues}
\end{equation}
Incompatible rows vanish. The rows are orthogonal, so $L_{2/3}(\widehat\psi)\leq9/25$. Thus $c_{\widehat\psi}(2/3)\geq-2\logb(9/25)>c_\psi(2/3)$. Dividing by $2/3$ gives a strict increase at $\alpha=3/5$. By \eqref{eq:exponent},
\begin{equation}
 \Ex(q;R;\widehat A|B)_{\widehat\psi}
 \geq-2\logb(9/25)-4q/3>-2\logb(2/5)
 \quad\text{for }0\leq q<\tfrac32\logb(10/9).
 \label{eq:aftererase}
\end{equation}
By \eqref{eq:beforeerase}, $\Ex(q;R;A|B)_\psi\leq\Ex(0;R;A|B)_\psi\leq-2\logb(2/5)$. Bob's earlier map would now have to send $d$ orthogonal inputs to one unit vector, which no contraction can do.

For any fixed $0<s<1$, choose $d\geq\max\{5^{1/(1-s)},25^{1/s}\}$ in \eqref{eq:twoflags}. With the same probabilities and weights, the four entries of the matrix in \eqref{eq:flagvalues} become $1,5d^{-2s},5d^{-(1-s)},25d^{-s}$, all at most one. Thus $c_\psi(s)\leq\Ex(0;R;A|B)_\psi<-2\logb(9/25)\leq c_{\widehat\psi}(s)$. Consequently, data processing on $A$ and symmetry in $R,A$ fail at every interior order by \eqref{eq:idpi}, with $d$ depending on the order. Data processing holds on $A$ at both endpoints. At order one this is standard, and at order one half we can append the channel to a recovery map~\cite[Proposition~3]{SW}.

For $d=125$, let $\ell_\psi(q)$ be the larger of the two optimized lower bounds on the exponent from~\cite[Eqs.~(3.17)--(3.18)]{LWD}. Take final entanglement rank one and square the bounds to match our fidelity convention. Maximally entangled assistance suffices by Theorem~\ref{thm:main}. Both expressions obey data processing on their second argument, here $A$~\cite[Proposition~3.3(iii)]{LWD}. Thus for the rates in \eqref{eq:aftererase},
\begin{equation}
 \ell_{\widehat\psi}(q)\leq\ell_\psi(q)\leq\Ex(q;R;A|B)_\psi
 \leq-2\logb(2/5)<\Ex(q;R;\widehat A|B)_{\widehat\psi}.
 \label{eq:strictLWD}
\end{equation}

Why is the recovery endpoint suboptimal at zero rate? Bob can discard $B$ and prepare $\ket{0,\bot}_{\widehat A'}\ket{0,\emptyset}_{B'}$. Together with $R$, this gives the normalized $k=0$ part of the target on $R\widehat A'B'$. It has fidelity $p_0=1/5$ with that target. Thus
\begin{equation}
 c_{\widehat\psi}(1)\leq\logb5<-2\logb(9/25)\leq c_{\widehat\psi}(2/3).
 \label{eq:strictinterior}
\end{equation}
Since $c_{\widehat\psi}(0)=0$, every maximizing order at $q=0$ lies in the interior.
In particular, \eqref{eq:strictinterior} and the mean value theorem imply that $c_{\widehat\psi}'(s)<0$ for some $s\in(2/3,1)$. Thus $\Delta$ in \eqref{eq:delta} for the minimizing weights at a fixed order can even be negative.

\clearpage
\section{Computing both quantities to a prescribed accuracy}\label{sec:computation}
We measure complexity in the size of the explicit input, which can be exponential in the number of lattice sites.
\begin{theorem}[Efficient approximation]\label{thm:compute}
Let $\psi_{RABC}$ be pure, with either $\psi_{RAB}$ or $\psi_{ABC}$ given explicitly with rational real and imaginary parts. For rational inputs $\alpha\in[1/2,1]$, $q\geq0$, and $0<\varepsilon<1$, one can compute $\CMI{\alpha}$ in \eqref{eq:renyi} and \eqref{eq:introlimits} and $\Ex(q)$ in \eqref{eq:exdef} to additive error $\varepsilon$ in time polynomial in the binary input length and $\logb(1/\varepsilon)$.
\end{theorem}
\begin{proof}
Given $\psi_{ABC}$, form $G$ by \eqref{eq:Gintro}. Given $\psi_{RAB}$, we can first purify it exactly with rational amplitudes. Indeed, elimination with positive diagonal pivots gives a sum of terms $(a/b)\ket v\!\bra v$ with rational vectors and positive integers $a,b$. Zero diagonal entries give zero rows. The coefficients have polynomial bit length since the elimination entries are ratios of minors. Each base-four digit $d_j$ of $ab$ gives $d_j$ copies of $(2^j/b)^2$ in a sum of squares for $a/b$. Attach a distinct orthogonal label on $C$ to each corresponding vector $(2^j/b)\ket v$ and sum. Tracing out $R$ now gives a rational matrix on $ABC$.

\paragraph{Order one.}
For $\alpha=1$, use the four entropies in \eqref{eq:threshold}, replacing $H(RB)_\psi$ and $H(RAB)_\psi$ by $H(AC)_\psi$ and $H(C)_\psi$ if the input is $\psi_{ABC}$. For each marginal of dimension $D$, approximate each eigenvalue in $[0,1]$ to within $\eta=(\varepsilon/(16D))^2$. Bisection suffices because the number of eigenvalues above a rational threshold $x$ is the number of positive eigenvalues of $\rho-xI$, where $\rho$ denotes the marginal. We count them by congruence transformations in rational arithmetic, using a nonzero diagonal entry as a pivot whenever possible. If all diagonal entries vanish, any nonzero off-diagonal entry gives a two-dimensional pivot with one eigenvalue of each sign. Inertia is preserved under congruence, and the same minor bound gives polynomial bit length.

For $h(y)\defeq-y\logb y$ when $0<y\leq1$ and $h(0)\defeq0$, we have $|h(y)-h(x)|\leq2\sqrt{y-x}$ for $0\leq x<y\leq1$. Indeed, concavity bounds the difference from above by $h(y-x)\leq2\sqrt{y-x}$ and from below by $-(y-x)/\ln 2$. Thus the eigenvalue errors contribute at most $2D\sqrt\eta=\varepsilon/8$ per entropy. This leaves $\varepsilon/2$ for evaluating the four sums by the logarithm procedure below.

\paragraph{Orders below one.}
For $0<s\leq1$, to compute $c_\psi(s)=2\logb t_s$ to accuracy $\delta$, approximate $t_s$ in \eqref{eq:psd} to $\delta/8$, clip to $[1,|A|]$ by \eqref{eq:ibounds}, and evaluate $2\logb t_s$ to $\delta/2$. Its derivative is less than four on this interval. Scaling to $[1,2]$ and expanding $\ln x=2\operatorname{arctanh}((x-1)/(x+1))$ suffices. For $\CMI{\alpha}$ use $\delta=s\varepsilon$ before dividing by $s$ in \eqref{eq:psdvalue}. For $\alpha=a/b$, we have $\logb(1/s)\leq\logb b$.

For polynomial-time optimization we bound the feasible set between two balls in the affine space of the constraints~\cite[Theorem~1.1]{dKV}. Use one block diagonal matrix of order $\ell$ with linear trace and consistency conditions, replacing each Hermitian $X+iY$ by $\left(\begin{smallmatrix} X&-Y\\Y&X\end{smallmatrix}\right)$. A positive diagonal entry of $\psi_{ABC}$ gives a nonzero entry of $G$ from which to read $t$ in \eqref{eq:psd}. For $d=|A||B||C|$ and tree depth $k$ in \eqref{eq:leaves}, $\ell=O((k+1)d^2)$. Use $k=0$ for $s=1$.

The scalar $t$ in \eqref{eq:psd} is unrestricted in sign. Take $t=0$, maximally mixed states, and $u=1/(4d)$. For $k=0$ all blocks are at least $I/d$. For $k>0$ set both roots to $uI$. At internal depth $j>0$ set each variable to $u(1+4^{j-k})I$. For a node at depth $j$ put $h=4^{j-k}\leq1/4$. One child contains a $D_0$ or $D_1$ leaf and is at least $u(1+4h)I$. The other is at least $uI$. Lower the diagonals in \eqref{eq:halfblock} to these bounds and divide by $u$. Each resulting two-by-two block has off-diagonal entries at most $1+h$, determinant at least $2h-h^2\geq h$, and trace at most three. Thus a relative Frobenius ball of radius $u4^{-k}/3$ about this point is feasible. Every feasible root is at most $I$, and then so is each node by \eqref{eq:halfblock}. Thus the Frobenius norm is at most the trace, at most $\ell$. Both the inner radius and the outer radius $2\ell$ have polynomial bit length.

\newpage
\paragraph{Maximizing over the order.}
The function $f(s)\defeq c_\psi(s)-2sq$ is concave with $f(0)=0$ and $f(s)\leq Ks$ by \eqref{eq:ibounds}, for $K=2\lceil\logb(2|A|)\rceil$. Thus $f(y)-f(x)\leq (y-x)f(y)/y\leq K(y-x)$ for $0\leq x<y\leq1$ by concavity. Start with $[a,b]=[0,1]$ and use $f(0)=0$ directly. Evaluate $f$ to accuracy $\delta=\varepsilon/2$ at the endpoints and the quartiles $u=a+(b-a)/4$ and $v=b-(b-a)/4$. If the estimate at $u$ is at most that at $v$, retain $[u,b]$. For every discarded $x<u$, concavity gives
\begin{equation}
 f(x)-f(u)\leq\frac{u-x}{v-u}(f(u)-f(v))\leq\tfrac12(2\delta)=\delta .
 \label{eq:quartile}
\end{equation}
Otherwise retain $[a,v]$ by the symmetric argument. Keep the best estimate ever obtained. After $\lceil\log_{4/3}(2K/\varepsilon)\rceil$ iterations, the width is at most $\delta/K$, so every remaining value is at most $f(a)+\delta$. Thus the best estimate differs from \eqref{eq:exponent} by at most $2\delta=\varepsilon$. Each iteration adds at most two binary digits to the sample points. This concludes the proof.
\end{proof}

\endgroup
\renewcommand{\bibsection}{\section*{\refname}\addcontentsline{toc}{section}{\refname}}

\end{document}